\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={A Deterministic FPTAS for Makespan Scheduling on a Fixed Number of Uniformly Related Machines},
  pdfauthor={Klaus Jansen and Corinna Wambsganz}]{hyperref}
\setlist[enumerate]{leftmargin=*,itemsep=4pt,topsep=6pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\work}[1]{p(#1)}
\newcommand{\softO}[2]{\widetilde{O}_{#1}\!\left(#2\right)}
\newcommand{\dotcup}{\mathbin{\dot\cup}}
\DeclareMathOperator{\supp}{supp}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\title{A Deterministic FPTAS for Makespan Scheduling\\
on a Fixed Number of Uniformly Related Machines}
\author{Klaus Jansen\\[2pt]\normalsize Kiel University
\and
Corinna Wambsganz\\[2pt]\normalsize Kiel University}
\date{14 November 2026\\[3pt]\small Revised 16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For any fixed number $m$ of uniformly related machines, we give a deterministic
algorithm that assigns $n$ jobs of arbitrary positive work to machines of arbitrary
positive speed. It achieves makespan at most $(1+\eps)$ times optimum in
$\softO{m}{n+\eps^{-(m-1)}}$ word operations. This matches the accuracy exponent
of the randomized scheme of Chen, Hu, Lian, Mao and Zhang
\cite[Theorem~1.1]{chen2027}. The main step is to partition the jobs so that every
relevant vector of machine workloads has a nearby, jointly realizable assignment
balanced across the two parts. The imbalance in each coordinate depends on that
machine's own workload. To construct the partitions within the time bound, we count
their intermediate tables across all current job groups. If the tables become
large, their entries already suffice to finish the computation.
\end{abstract}

\section{Introduction}
\label{sec:introduction}

In makespan scheduling on uniformly related machines, job $j$ has work $p_j>0$
and machine $i$ has speed $s_i>0$. Assigning job $j$ to machine $i$ occupies that
machine for $p_j/s_i$ time units. All jobs are available at time zero, and each
job runs without interruption on one machine. The makespan $C_{\max}$ is the
time when the last machine finishes, and $\OPT$ is its least possible value.
Following the three-field scheduling notation of Graham et al.\
\cite{graham1979}, we write $Q_m\Vert C_{\max}$ for this problem on a fixed
number $m$ of machines.

\begin{theorem}[Main result]
\label{thm:main}\label{thm:1.1}
Fix $m\ge2$. Given $n$ jobs and $m$ machines with positive rational works and
speeds, and $0<\eps<1$, a deterministic algorithm returns an assignment of
makespan at most $(1+\eps)\OPT$ in
\[
  \softO{m}{n+\eps^{-(m-1)}}
\]
word operations. The constants and logarithmic exponents are independent of
the ratio of the largest speed to the smallest.
\end{theorem}

Here $\widetilde O_m$ suppresses powers of $\log(n+2)$ and $\log(2/\eps)$
and constants depending on $m$. Arithmetic on the original rational input is
charged separately when its operands exceed a machine word
(Section~\ref{sec:model}). The bit running time is polynomial in the binary
input length and $1/\eps$ for fixed $m$. A family of algorithms with this
property and the stated approximation guarantee is called a fully
polynomial-time approximation scheme (FPTAS); this is the approximation
notion used in the earlier fixed-machine schemes
\cite{sahni1976,horowitz1976,jansen2001}.

\paragraph{Related work.}
Sahni \cite{sahni1976} developed approximation schemes for scheduling on a
fixed number of identical processors. Horowitz and Sahni
\cite{horowitz1976} treated nonidentical processors, including uniformly
related machines. Jansen and Porkolab \cite{jansen2001} obtained FPTASs for
fixed numbers of unrelated machines with running time linear in the number
of jobs. Fishkin, Jansen and Mastrolilli \cite{fishkin2008} developed grouping
techniques that separate a linear input-processing term from the dependence
on the accuracy. Jansen and Mastrolilli \cite{jansenmastrolilli2010} further
obtained running time $O(n)+(m/\eps)^{O(m)}$ for fixed-machine unrelated
scheduling. These unrelated-machine results also apply to uniformly related
machines.

When the number of uniform machines is part of the input, Hochbaum and
Shmoys \cite{hochbaum1988} gave a polynomial-time approximation scheme using
dual approximation. Jansen \cite{jansen2010} obtained an efficient
polynomial-time approximation scheme (EPTAS), in which the degree of the
polynomial dependence on the input size is independent of $\eps$, with
running time $2^{O(\eps^{-2}\log^3(1/\eps))}+\operatorname{poly}(n)$.
Jansen, Klein and Verschae \cite{jansen2016} reduced the accuracy dependence
to $2^{\widetilde O(1/\eps)}+\operatorname{poly}(n)$ for related machines.
Jansen, Schumacher and Solis-Oba \cite{jansen2026} give a faster EPTAS for
uniform machines.

For fixed $m$, Chen, Hu, Lian, Mao and Zhang
\cite[Theorem~1.1]{chen2027} obtain the running time in
Theorem~\ref{thm:main} with high probability. Their work is a public 2026
manuscript submitted to STOC~2027. Their algorithm records the work on
$m-1$ machines, separates machines at a gap in their target workloads, and
uses random partitions to produce smaller subproblems. Its dense case uses
a rectangular progression in a sum of sets of attainable workload vectors
\cite{chen2027}. Our algorithm retains their scheduling reduction and
dense-case strategy. For deterministic partitioning, we draw on Chan's
construction of small sets that balance a representative of each attainable
subset sum \cite{chan2026}. The canonical-subset construction has antecedents
in the subset-sum algorithm of Koiliaris and Xu \cite{koiliaris2019}, and the
recursive balanced-partition approach builds on Bringmann's randomized
subset-sum algorithm \cite{bringmann2017}; Chan explains these connections
and supplies deterministic constructions \cite{chan2026}.

\paragraph{New techniques.}
A \emph{job group} $X$ is an indexed subset of the current normalized job
occurrences on which a recursive profile computation operates. At each stage,
the current groups are pairwise disjoint. We construct
one partition $X=X'\dotcup X''$ with the following guarantee: for every
attainable workload vector on $X$, there is a nearby assignment whose work
on each machine divides almost equally between the two parts $X'$ and
$X''$. The representative assignment may depend on the target vector; the
partition is common to all targets. A job group in this recursive sense is
distinct from a \emph{grouped job} created in preprocessing: the latter is
one replacement job representing several original small jobs, as defined in
Lemma~\ref{lem:12.2}. Three ingredients give the construction.

\begin{enumerate}
\item When several machines use few jobs in a size interval, we record both
their counts and their work exactly. We solve the smaller-dimensional
approximation problem for the other machines on the jobs left over from each
such choice. This preserves disjointness.

\item We express each machine's representative job set as a union of small,
explicitly listed sets. We bound the number of sets for machine $i$ in terms
of its own job count. Choosing successively larger thresholds for gaps
between workload scales makes those individual bounds compatible. A
deterministic discrepancy construction then balances the work of the listed
sets. This construction adapts the canonical-set and halving approach of
Chan \cite{chan2026}; Sections~\ref{sec:canonical} and
\ref{sec:balanced} give the machine-specific statements and their proofs.

\item We count intermediate table entries across all current job groups.
When the total becomes large, some groups of small total work already
support a grid of attainable workloads, up to the rounding error.
Assignments on the remaining jobs extend the grid to the whole target
range. This follows the dense-case strategy of Chen et al.\
\cite{chen2027}. For the projection-closed sets arising here, we give a direct
proof of the required grid property.
\end{enumerate}

\section{The scheduling algorithm}
\label{sec:algorithm}

For an assignment, its work profile is the vector of total work assigned to
each machine, before division by machine speed. Our algorithm tests a
makespan threshold and recovers an assignment whenever the test succeeds.
This is the dual-approximation approach to scheduling
\cite{hochbaum1988}. The reduction to normalized workload profiles follows
Chen et al.\ \cite[Appendix~C]{chen2027}. In the description below, $u$ is an
integer of order $1/\eps$ up to logarithmic factors. Its choice absorbs all
accumulated rounding errors. The threshold test has two guarantees:
it accepts every $T\ge\OPT$, and every acceptance returns an actual
schedule of makespan at most $(1+\eps/4)T$. Its complete procedure is
specified in Section~\ref{sec:threshold-procedure}; the proof is completed
in Section~\ref{sec:reduction}.

\begin{enumerate}
\item \textbf{Search over makespans.}
Write $P=\sum_j p_j$. Begin with the lower bound $P/\sum_i s_i$ and the
feasible upper bound $P/\max_i s_i$. Test their midpoint $T$. A rejection
raises the lower endpoint. An acceptance lowers the upper endpoint and
stores the schedule. Stop when the interval width is at most $\eps/4$ times
the initial lower bound. Lemma~\ref{lem:12.3} and the proof of
Theorem~\ref{thm:main} justify this search using the two guarantees of the
approximate threshold test, as in dual approximation \cite{hochbaum1988}.

\item \textbf{Reduce a threshold to work profiles.}
For target capacities $s_iT$, combine very small original jobs into grouped
jobs, set aside the final incomplete group, and round the grouped works
down. Split the resulting jobs into size classes whose largest and smallest
works differ by a factor of less than two. Rescale each class to integer
works in $[u,2u)$. There are $O_m(u)$ grouped jobs and retained original large
jobs in total. Section~\ref{sec:instance-normalization} proves that a feasible schedule survives
these operations within the specified enlargement of the fastest machine's
capacity. The use of grouping and rounding has its antecedents in
\cite{fishkin2008}; the reduction used here follows
\cite[Appendix~C]{chen2027}.

\item \textbf{Compute profiles of a size class.}
Divide the possible work on each machine into geometric intervals. Fix one
interval per active machine and omit the coordinate with largest lower
endpoint. The total work of the class determines that coordinate when a full
assignment is recovered. For the remaining coordinates, repeatedly partition
job groups using the balanced representatives. Stop as soon as one
coordinate uses few jobs in each group, or as soon as the intermediate tables
yield a grid. The first outcome permits direct merging. In the second
outcome, adding prefixes of jobs outside the selected groups covers the
required range. Section~\ref{sec:11.1} gives the precise loop, implementing the
workload-window and dense-case framework of \cite{chen2027} with deterministic
partitions inspired by \cite{chan2026}.

\item \textbf{Merge classes and return jobs to machines.}
Put all class profiles on a common grid measured in the original capacity
units. Add profiles from disjoint classes, retain the vectors within the
enlarged capacities, and recover one assignment from its recorded choices.
Undo the preprocessing grouping. If no vector survives, reject $T$.
Section~\ref{sec:12} proves completeness, soundness, and the accumulated-error
bound for this merge, following the scheduling framework of
\cite[Appendix~C]{chen2027}.
\end{enumerate}

There are two directions to prove. Every feasible target must survive
rounding and merging, and each accepted vector must describe a recoverable
schedule with the claimed makespan. We record both properties at the level
of one profile list and carry them through every stage.

The presentation follows these operations. We first prove the grouping and
rounding reductions and state the full threshold-test procedure. We then
define its profile interfaces and give the normalized algorithm, before
constructing and proving its subroutines. The final section verifies the
class merge, restores the original jobs, and completes the makespan search.

\section{Model, terminology, and approximation interfaces}
\label{sec:model}

The jobs form an indexed list $J=\{1,\ldots,n\}$. For $S\subseteq J$, define
\[
  \work{S}=\sum_{j\in S}p_j.
\]
An assignment is a function $\sigma:J\to\{1,\ldots,m\}$. For each $i \in [m]$, we write
\[
  J_i(\sigma)=\{j\in J:\sigma(j)=i\},\qquad
  w_i(\sigma)=\work{J_i(\sigma)},\qquad
  C_i(\sigma)=\frac{w_i(\sigma)}{s_i}.
\]
Here $w_i$ is the assigned work and $C_i$ is machine $i$'s completion time
when it processes its assigned jobs without idle time. We suppress $\sigma$
when the assignment is clear. The standard scheduling objective is
\cite{graham1979}
\[
  C_{\max}(\sigma)=\max_{1\le i\le m}C_i(\sigma),\qquad
  \OPT=\min_{\sigma}C_{\max}(\sigma).
\]
Let $P=\work{J}$. A fractional assignment may split a job among machines;
an integral assignment assigns it to one machine. The output schedule is
integral and nonpreemptive.

A partial assignment in dimension $d$ is a tuple of pairwise disjoint
subsets $(J_1,\ldots,J_d)$ of the job indices. Its partial work profile is
$(\work{J_1},\ldots,\work{J_d})$. Indices $1,\ldots,d$ refer to the explicit
machines. Unselected jobs are assigned to one additional, implicit machine
when a complete assignment is required. Thus $d=m-1$ suffices for complete
scheduling; this workload representation is also used in
\cite[Appendix~C]{chen2027}. Each occurrence retains its job identity even
when several occurrences have the same work.

For finite sets $A,B\subseteq\R^d$, their sumset is
$A+B=\{a+b:a\in A,\ b\in B\}$; $kA$ denotes the sum of $k$ copies of $A$.
For a finite integer set $A\subseteq\Z^d$, its \emph{indicator array}
$\mathbf{1}_A:\Z^d\to\{0,1\}$ is defined by
\[
  \mathbf{1}_A(x)=
  \begin{cases}
    1,&x\in A,\\
    0,&x\notin A.
  \end{cases}
\]
The \emph{support} of a finitely supported array $f$ is
$\supp(f)=\{x:f(x)\ne0\}$. The convolution of arrays $f$ and $g$ is
\[
  (f*g)(z)=\sum_{a\in\Z^d} f(a)g(z-a).
\]
In particular, $(\mathbf{1}_A*\mathbf{1}_B)(z)$ counts the decompositions
$z=a+b$ with $a\in A$ and $b\in B$. Consequently
\[
  \supp(\mathbf{1}_A*\mathbf{1}_B)=A+B.
\]
Replacing each positive coefficient by one retains this support. This is
the standard sumset computation to which we apply deterministic sparse
nonnegative convolution \cite{bringmann2022}. Rational work proxies are
converted to integer indices on their specified coordinate grids before
convolution.

The $i$th axis projection of $x$ is $x_i e_i$, where $e_i$ is the $i$th unit vector. A set is \emph{axis-projection closed} if it contains every such projection of its points. Deleting all explicit machine assignments except the $i$th yields the corresponding axis projection of a partial profile.
Deleting all explicit assignments yields zero. These operations justify adding axis projections and zero to a represented support while preserving physical realizability, as in \cite[Lemma~5.6]{chen2027}.

\begin{definition}[Approximate profile list]
\label{def:3.1}
Let $\mathcal P$ be the set of physical partial profiles, let $W$ be a
specified window, and let $E_i\ge0$ be prescribed errors. A finite list $A$
is an approximation to $\mathcal P$ in $W$ if
\begin{enumerate}[label=(\roman*)]
\item each $w\in\mathcal P\cap W$ has a representative $x\in A$ with
$|x_i-w_i|\le E_i$ for every coordinate $i$; and
\item each $x\in A$ has a stored physical preimage $w'\in\mathcal P$ with
$|x_i-w_i'|\le E_i$ for every coordinate $i$.
\end{enumerate}
The point $x$ is called a \emph{proxy}. The physical preimage need not lie in
$W$. For a prescribed $0\le\eta<1$, a \emph{relative list} replaces these
inequalities by $|x_i-w_i|\le\eta w_i$ and
$|x_i-w_i'|\le\eta w_i'$, respectively. A zero coordinate must then remain
exactly zero.
\end{definition}

The two directions are essential. Deduplicating proxies may choose a
different physical preimage from the target assignment being approximated.
All proofs account for both errors.

A \emph{witness} is an assignment that realizes a stored point within its
stated error. A \emph{witness representation} is a collection of records
allowing a selected proxy's actual disjoint job sets to be recovered. An
alternative record chooses one option; a sum record combines assignments
on disjoint physical job sets. These records form a directed acyclic graph,
that is, a directed graph with no directed cycle. The sumset witnesses used
below combine the sparse-convolution algorithm of Bringmann, Fischer and
Nakos \cite{bringmann2022} with the simultaneous witness-recovery algorithm
of Aumann et al.\ \cite[Theorem~12]{aumann2011}; Section~\ref{sec:primitives} states the precise
contracts and proves the combination.

Let $u\ge2$ be the integer inverse internal precision used by the normalized
subproblems below. For those integer algorithms, the word length is
$O_m(\log(n+u+2))$, with dimension-dependent logarithmic factors allowed.
Exact integer capacities for the normalized tables may be obtained by taking
floors because the rounded works are integers. For original rational data,
we additionally charge reading its binary encoding and performing the exact
additions, comparisons, and floors in preprocessing and threshold search.
Those operations have bit cost polynomial in the input encoding length.
Thus Theorem~\ref{thm:main} is a word-operation bound, with the original-input
arithmetic charged separately; it does not assert a strongly polynomial bit
bound independent of the speed encodings. Rational job works cause no
difficulty: normalization uses exact comparisons and floors and does not
enumerate their denominators.

\section{Convolution, balanced partitions, and grids}
\label{sec:primitives}

We state the external ingredients that we need for our algorithm. The
convolution, reconstruction, and discrepancy theorems are invoked from the
cited literature. We include elementary proofs of the separating-family
and additive-combinatorial consequences, with their antecedents identified
at the point of use. The scheduling-specific reductions are proved in the
later sections.

\begin{theorem}[Sparse nonnegative convolution,{\cite[Theorem~1.1, full version]{bringmann2022}}]\label{thm:4.1}
Let $A$ and $B$ be nonnegative integer arrays supplied in sparse form as
lists of their nonzero index--value pairs. Write
$s_A=|\supp(A)|$, $s_B=|\supp(B)|$, and $t=|\supp(A*B)|$.
For a polynomially bounded index universe and polynomially bounded
coefficients, their convolution can be computed deterministically in
\[
 \widetilde O(s_A+s_B+t+1)
\]
time. If both supports are nonempty, this is $\widetilde O(t)$, including
input reading. More generally, the hidden factors depend logarithmically
on the index universe and the largest output coefficient.
\end{theorem}

The sparse-input convention is necessary: reading a dense array of length $U$ would itself cost $\Omega(U)$, even if it contained few nonzero entries. For nonempty nonnegative inputs,
$\supp(A*B)=\supp(A)+\supp(B)$ and translation by a fixed element of either support shows $t\ge\max\{s_A,s_B\}$. If an input support is empty, the output is empty and is handled directly with the stated input-cost bound. Fixed-dimensional vector indices are permitted after mixed-radix encoding with enough padding to prevent carries. Translate each support separately so that all its coordinates are nonnegative. Let $R_i$ bound coordinate $i$ of every point in either translated support. Use radix $2R_i+1$ in that coordinate, omitting coordinates with $R_i=0$. Each sum coordinate is at most $2R_i$ and hence smaller than its radix, so decoding introduces no carries. Restore the sum of the two input offsets after decoding. For a dense box with $V_i$ integer positions in coordinate $i$, the same bound gives $\widetilde O_d(\prod_i V_i)$ time in fixed dimension.

\begin{theorem}[Simultaneous witness extraction,{\cite[Theorem 12]{aumann2011}}]\label{thm:4.2}
Suppose $h$ nonempty sets $W_z\subseteq\{1,\ldots,M\}$ are specified by
an oracle that, for any query set $Q$, returns both
$|W_z\cap Q|$ and $\sum_{j\in W_z\cap Q}j$ for every $z$ in time $O(f)$.
Assume $f=\Omega(M+h)$. There is a deterministic algorithm finding one
element of every $W_z$ in
\[
 O\bigl(f\log(h+2)\operatorname{polylog}(M+2)\bigr)
\]
time.
\end{theorem}

\begin{lemma}[One witness for every sumset point]\label{lem:4.3}
Let $A$ and $B$ be nonempty sparse sets of positions. One
decomposition $z=a+b$ can be stored for every $z\in A+B$ in
$\widetilde O_d(|A+B|)$ time. Empty supports are handled directly; a uniform bound including input reading is
$\widetilde O_d(|A|+|B|+|A+B|+1)$.
\end{lemma}

\begin{proof}
This is the standard convolution-oracle application of simultaneous reconstruction; cf.\ \cite[Theorem~1.1, full version]{bringmann2022} and \cite[Theorem~12]{aumann2011}. First compute $A+B$ using Theorem~\ref{thm:4.1}. Enumerate $A=\{a_1,\ldots,a_M\}$ and put
\[
 W_z=\{j:z-a_j\in B\}\qquad(z\in A+B).
\]
For a query $Q\subseteq \{1, \ldots, M\}$, construct the two arrays
\[
F_Q(x) = \begin{cases}
    1, & x=a_j \text{ for some } j\in Q,\\
    0, & \text{otherwise,}
\end{cases}
\]
and
\[
G_Q(x) = \begin{cases}
    j, & x=a_j \text{ for some } j\in Q,\\
    0, & \text{otherwise,}
\end{cases}
\]
and convolve them with the indicator array of $B$. We get $(F_Q*\mathbf{1}_B)(z) = \sum_{j \in Q}\mathbf{1}_B(z-a_j) = |W_z \cap Q|$ and $(G_Q*\mathbf{1}_B)(z) = \sum_{j \in Q}j\mathbf{1}_B(z-a_j) = \sum_{j \in W_z \cap Q}j$. Both convolution supports are contained in $A+B$, and their coefficients are at most $M^2$. Apply Theorems~\ref{thm:4.1} and~\ref{thm:4.2}; decode vector indices and store the two predecessor pointers.

To check the input cost, put $t=|A+B|$. Translation by any fixed member of $B$ injects $A$ into $A+B$, and the symmetric argument gives $t\ge\max\{|A|,|B|\}$. Reading a query and filling zero answers for outputs absent from its convolution therefore cost $O(t)$. In the reconstruction theorem, the universe size is $M$, the number of hidden sets is $t$, and one oracle call costs $f=\widetilde O(t)\ge\Omega(M+t)$. Thus, we obtain with $O(f\log(t+2)\operatorname{polylog}(M+2))$ the claimed running time.
The construction never queries or scans a dense index universe.
\end{proof}

The next lemma is a perfect-hash-family construction. Its use of a quadratic number of buckets is standard in perfect hashing \cite{fks1984} and in the derandomization described by Alon, Yuster, and Zwick~\cite[Section~4]{ayz1995}. The elementary construction is included because its polynomial dependence on the small parameter is sufficient here.

\begin{lemma}[Separating a small set of occurrences]\label{lem:4.4}
Let $N,b\ge1$ be integers. In $N\operatorname{poly}(b,\log(N+2))$ time one can list a family of $\operatorname{poly}(b,\log(N+2))$ maps from $N$ occurrence indices to $b^2$ buckets such that every set of at most $b$ indices is sent to distinct buckets by at least one map.
\end{lemma}

\begin{proof}
For $b=1$ use one bucket, and for $N\le b^2$ use the identity map. Otherwise, Bertrand's postulate allows a prime $p$ between
$2b^2\lceil\log_2(N+2)\rceil$ and twice that integer; find one by trial division. Write each occurrence index in base $p$ and interpret its digits as the coefficients of a polynomial over $\Z/p\Z$. These polynomials are distinct and have degree at most $\lceil\log_2(N+2)\rceil$. For a fixed set of at most $b$ indices, two indices collide at some value $t$ if their respective polynomials evaluated at this value $t$ have the same result, so, if their difference evaluated at $t$ is 0. Since their difference is a polynomial of degree at most $\lceil\log_2(N+2)\rceil$, it has at most $\lceil\log_2(N+2)\rceil$ roots. Taking the union over all pairs, there are at most $\binom{b}{2}\lceil\log_2(N+2)\rceil < p$ evaluation points $t$ that cause collisions. Some evaluation therefore sends the selected indices to distinct residues. Now, we want to sort these residues in $b^2$ buckets. Therefore, we try for every nonzero multiplier $a \in \{1,\ldots, p-1\}$ the map $h_a(z) = [az]_p \mod b^2$ where $z$ is a residue and $[az]_p$ denotes the unique integer in \(\{0, \ldots, p-1\}\) congruent to $az \mod p$. We show that at least one multiplier works simultaneously for all the residues. Fix two distinct residues $z$ and $z'$. For a particular multiplier $a$, write $r = [az]_p$ and $r'=[az']_p$. Since $a \neq 0$ and $p$ is prime, the multiplication by $a$ preserves distinctness modulo $p$ and we have $r \neq r'$. We have $0 < |r-r'| \leq p-1$. We get a collision iff $r \mod b^2 = r' \mod b^2$. Therefore, a collision requires $r - r' \in \{\pm b^2, \pm 2b^2, \ldots, \pm \lfloor\frac{p-1}{b^2}\rfloor b^2\}$. Define $d \coloneqq r - r'$. We have $a(z-z') \equiv d\  (\text{mod } p)$ by the definition of $d$ and since $z-z'\neq 0$ modulo $p$, it has a multiplicative inverse. Thus, there is a unique candidate $a \equiv d(z-z')^{-1}\ (\text{mod } p)$ and at most $2\lfloor(p-1)/b^2\rfloor$ multipliers are excluded for each pair. All pairs together exclude at most
\[
 2\binom b2\left\lfloor\frac{p-1}{b^2}\right\rfloor
 \le\frac{b-1}{b}(p-1)<p-1
\]
multipliers. Hence some multiplier separates the entire selected set. There are $p$ choices of the evaluation point $t$ and $p-1$ choices of the nonzero multiplier $a$. Thus, the exhaustive family has at most $p(p-1)$ maps and can be evaluated on all $N$ indices within the stated time. In our applications $b$ is a fixed power of a logarithm.
\end{proof}

\begin{theorem}[Deterministic discrepancy partition,{\cite[Lemma~2.3]{chan2026},\cite{chazelle2000}}]\label{thm:4.5}
For a universe $X$ and an explicitly listed family $\mathcal F$ of sets of size at most $k$, a deterministic partition $X=X'\dotcup X''$ satisfying
\[
  \forall S\in\mathcal F: \qquad\left||S\cap X'|-\frac{|S|}{2}\right|
 \le C\sqrt{|S|\log(|\mathcal F|+2)}
\]
can be found in $O(|X|+k|\mathcal F|)$ time, for an absolute constant $C$.
\end{theorem}

The displayed deviation of the number of elements of a set from half its cardinality is its discrepancy. An \emph{axis grid} is a set of the form \(G=\{(a_1 + k_1h_1, \ldots, a_d + k_dh_d): k_i \in \{0,1,\ldots,M_i\} \text{ for every }i\}\) where \(a=(a_1, \ldots,a_d) \in \mathbb{R}^d\) is the \textit{starting point}, \(h_i > 0\) is the \textit{spacing in coordinate \(i\)} and \(M_i \in \mathbb{Z}_{\geq 0}\) is the \textit{number of steps in coordinate \(i\)}. Its side length in a coordinate is the difference between its last and first elements.

The following finite-group diameter bound is a standard consequence of sumset expansion.

\begin{claim}[{\cite[Corollary~6.3]{hamidoune2008}}]\label{claim:4.6}
Let $E$ be a generating subset of a finite abelian group $G$ of order $b$
with $0\in E$. Every element of $G$ is a sum of at most
$\lceil2b/|E|\rceil-1$ elements of $E$.
\end{claim}

\begin{proof}
Corollary~6.3, equation~(6.2), of \cite{hamidoune2008} gives
\[
 |jE|\ge\min\{b,(j+1)|E|/2\}\qquad(j\ge1).
\]
Taking $j=\lceil2b/|E|\rceil-1\ge1$ makes the right-hand side equal to
$b$, so $jE=G$.
\end{proof}

Finite-addition theorems of the following form have a long history; see S\'ark\"ozy~\cite{sarkozy1989}. Lev gives a stronger block-of-multiples statement~\cite[Lemma~1(ii)]{lev1997}. We retain an elementary proof with the nonoptimized constant sufficient for Lemma~\ref{lem:4.8} and the density thresholds in our scheduling algorithm.

\begin{lemma}[Consecutive multiples in a repeated sum]\label{lem:4.7}
Let $A\subseteq\{0,\ldots,M\}$ contain zero and a positive element, where $M\ge1$ is an integer. Write $a=|A|$ and $g=\gcd(A)$. If the integer $k$ satisfies $k\ge32M/a$, then $kA$ contains a translate of $\{0,g,2g,\ldots,Mg\}$.
\end{lemma}

\begin{proof}
Divide $A$ by $g$, call the resulting set $D$, and put $b=\max D$. The residues of $D$ modulo $b$ form a generating set $E$ of $G=\Z/b\Z$ containing zero. The only coincident residues of distinct elements of $D$ are those of $0$ and $b$, so $|E|=a-1$. Put $t=\lceil2b/|E|\rceil$. Claim~\ref{claim:4.6} implies $tE=G$. For each residue choose a representative $y\in tD$, with $0\le y\le tb$. For an integer $z$ between $tb$ and $tb+M$, choose the representative of its residue and write $z=y+\ell b$ with $0\le\ell\le t+\lceil M/b\rceil$.
Thus, this entire interval is attainable with at most $2t+\lceil M/b\rceil$ summands from $D$. The inequalities $b\le M$, $b\ge a-1$, $a\le M+1$, and $a\ge2$ show that this number is at most $32M/a$:
\[
 2t+\lceil M/b\rceil = 2\lceil2b/|E|\rceil + \lceil M/b\rceil
 \le\frac{5M}{a-1}+3
 \le\frac{8M}{a-1}
 \le\frac{16M}{a}
 \le\frac{32M}{a}.
\]
Pad with zeros to obtain exactly $k$ summands, and multiply by $g$.
\end{proof}
The grid result below follows from a one-dimensional repeated-sum statement.

\begin{lemma}[A grid for a projection-closed set]\label{lem:4.8}
Let $B\subseteq\prod_{i=1}^d\{0,\ldots,M_i\}$ contain zero and every individual axis projection of each of its elements, with at least one positive value in each coordinate. Put $V=\prod_i(M_i+1)$. If an integer $q$ satisfies $q|B|\ge64dV$, then $qB$ contains an axis grid with at least $M_i$ steps of positive integral size in coordinate $i$.
\end{lemma}

\begin{proof}
Let $A_i$ be the set of values occurring in coordinate $i$ of $B$ and let $q$ be an integer satisfying $q|B|\ge64dV$. Counting the other coordinates gives
\[
 |B|\le\frac{|A_i|V}{M_i+1} \qquad \text{and with this}
 \qquad q|A_i|\ge64d(M_i+1).
\]
Allocate $k=\lfloor q/d\rfloor$ summands to each axis. Since $|B|\le V$, we have $q\ge64d$ and $k\ge q/(2d)\ge32M_i/|A_i|$. Lemma~\ref{lem:4.7} gives a progression with $M_i$ steps in $kA_i$. Projection closure puts $ae_i\in B$ for every $a\in A_i$. Choose one progression point on each axis independently and add the choices, using at most $dk\le q$ summands and padding with zeros. Their Cartesian product lies in $qB$.
\end{proof}

Chen et al.\ obtain a rectangular progression under the assumption that the set $B$ induces a full-dimensional lattice $\text{span}_{\mathbb{Z}}(B)$~\cite[Theorem~1.3]{chen2027}. The projection closure available here permits the separate allocation of summands to each coordinate in the preceding proof.

\section{Normalization and the threshold-test procedure}
\label{sec:instance-normalization}

We now give the reduction from the original rational scheduling instance to integer size classes, following Chen et al.\ \cite[Appendix~C]{chen2027}. Fix a positive threshold $T$, order the machines so that $t_i=s_iT$ satisfies $t_1\ge\cdots\ge t_m$, and take an integer $u\ge8m$ with $\theta=1/u$. At the end of this section, we specify the choice of $u$ in terms of $\eps$. Throughout the paper, $m$ remains the number of machines in the original instance, including in recursive calls, and we write $C_m=m^2$.

\begin{lemma}[Grouping and removal of very slow machines]\label{lem:12.2}
Fix a positive makespan threshold $T$, and put $t_i=s_iT$ with
$t_1\ge\cdots\ge t_m$. Choose $\theta=1/u\le1/(8m)$ and let $b=2\theta t_1/m$. If $P\le\sum_i t_i$ and $\max_jp_j\le t_1$, one can in $O(n+m)$ operations produce a grouped instance $I'$ on the retained machines with $t_i\ge b$, containing at most $m^2/(2\theta)$ jobs, each of work in $[b,t_1]$. Each job of $I'$ represents a disjoint set of original jobs, and all original jobs are represented except a residual set of total work less than $b$. Feasibility of $I$ at $t$ implies feasibility of $I'$ at
\[
 \bar t_1=t_1+2mb=(1+4\theta)t_1,
 \qquad \bar t_i=t_i\quad(i>1\text{ retained}).
\]
Feasibility of $I'$ at $\bar t$ implies feasibility of $I$ at $(\bar t_1+b,t_2,\ldots,t_m)$, with deleted machines left idle.
\end{lemma}

\begin{proof}
This is the grouping and machine-removal reduction of Chen et al.\ \cite[Appendix~C, proof of Lemma~3.2]{chen2027}, with the constants made explicit. Retain every original job of work at least $b$. Scan smaller jobs and close a group when its total first reaches $b$. Each group has work in $[b,2b)$; the final residual set has work below $b$. Replace complete groups by single jobs. The number retained is at most $P/b\le m^2/(2\theta)$ and $2b\le t_1$.

Consider a feasible original schedule and remove the residual set. A deleted machine contains only original small jobs. Move all such jobs to machine one; their total work is less than $(m-k)b$, where $k$ machines remain. Keep the original large jobs fixed. Treat the small-job work on each retained machine as a free slot, and place the grouped jobs one after each other in these free slots. Start with the first slot and go to the next slot, when the previous slot is full. By this technique, at most $k-1$ distinct groups get divided over two or more slots. Move each of those divided groups wholly to machine one. Other loads do not increase, and the first increases by less than $(m-k)b+2(k-1)b\le2mb$. This proves completeness. Conversely unpacking a group is exact, and only the residual set needs additional space.
\end{proof}

After grouping, $p_j$ denotes the work of a retained original job or a
grouped job; its record still identifies all original jobs it represents.
Let $k$ be the number of retained machines, numbered $1,\ldots,k$,
and let $\Delta=\theta b$ be the work unit used in the first rounding step.

\begin{lemma}[Normalization into integer size classes]
\label{lem:integer-normalization}
The jobs produced by Lemma~\ref{lem:12.2} can be partitioned into $O_m(\log(u+2))$ nonempty classes. For a class with scale $\alpha$, the normalized works $p''_j$ are integers in $[u,2u)$ and its retained capacities $t_i^{(\alpha)}$ are $O_m(u^2)$. There are at most $m^2u/2$ jobs over all classes.
Every assignment of the grouped jobs feasible at $\bar t$ induces a feasible normalized assignment in each class. In common work units,
\[
 (1-\theta)^2p_j\le\Delta\alpha(j)p''_j\le p_j,
\]
where $\alpha(j)$ is the scale of the class containing $j$.
\end{lemma}

\begin{proof}
Round each grouped work down to $p'_j=\floor*{p_j/\Delta}$, and set $t'_i=\floor*{\bar t_i/\Delta}$. Taking the floor of a capacity is exact for feasibility of integer works. By Lemma~\ref{lem:12.2}, we know $p_j \leq t_1$ and we get 
\[p'_j = \floor*{\frac{p_j}{\Delta}} \leq \frac{t_1}{2\theta^2t_1/m} = \frac{m}{2}u^2.\]
Since $p_j,t_i\ge b$ and $b/\Delta=u$ is integral,
\[
 u\le p'_j\le O_m(u^2),\qquad
 u\le t'_i\le O_m(u^2),\qquad
 (1-\theta)p_j\le\Delta p'_j\le p_j.
\]
For every $\alpha \in \{1,2,4, \ldots, 2^{\lfloor \log_2(mu/2) \rfloor}\}$, form the class $J_{\alpha} = \{j : \alpha u \leq p'_j < 2\alpha u\}$ and discard the class if it is empty. There are $O_m(\log(u+2))$ nonempty classes.
For each nonempty class $J_{\alpha}$, retain only machines $i$ with $t'_i\ge\alpha u$, and define for those machines and for all $j \in J_{\alpha}$
\[
 t_i^{(\alpha)}=\floor*{\frac{t'_i}{\alpha}},
 \qquad p''_j=\floor*{\frac{p'_j}{\alpha}}.
\]
This gives integer works in $[u,2u)$ and capacities $O_m(u^2)$. By Lemma~\ref{lem:12.2}, we have $P \leq \sum_{i=1}^m{t_i} \leq m t_1$. Since all jobs have work $p_j \geq b$ after applying Lemma~\ref{lem:12.2}, there are at most
\[
\frac{P}{b} \leq \frac{mt_1}{\frac{2\theta t_1}{m}} = \frac{m^2u}{2}
\]
jobs over all classes; rescaling does not change this count. Moreover, since $p_j' \geq \alpha u$, we obtain
\[
 (1-\theta)p'_j\le\alpha p''_j\le p'_j.
\]
Multiplying the two rounding inequalities proves the claimed bound.
Rounding down preserves each feasible assignment, and a machine with $t'_i<\alpha u$ cannot receive a job of that class before the second rounding. Thus, deleting such machines preserves feasibility. The fastest machine remains in every nonempty class because $\max_jp'_j\le t'_1$.
\end{proof}

\subsection{The threshold-test procedure}
\label{sec:threshold-procedure}

The remaining subroutine computes a two-sided approximate list of the
complete profiles of one normalized class, with coordinate error
$\widetilde O_m(t_i^{(\alpha)}/u)$ and time
$\widetilde O_m(N+u^{k-1})$. Lemma~\ref{lem:12.1} reduces this task to
partial profiles; the dimension induction and Proposition~\ref{prop:11.3}
establish the required solvers. We specify the outer procedure now and
prove its total error and running time in Section~\ref{sec:reduction}.

Fix dimension-dependent constants $C_{\mathrm{err}},a_m$ large enough
to bound the accumulated class-approximation and grid-rounding errors,
as verified in that proof. Use
\[
 e=C_{\mathrm{err}}u^{-1}\log^{a_m}(u+2),\qquad \eta=me,
 \qquad
 u=\left\lceil C\eps^{-1}\log^a(2+\eps^{-1})\right\rceil,
\]
where the fixed $C,a$ are sufficiently large that $u\ge8m$, $\eta\le1$,
and the final error factor is at most $1+\eps/4$.
These constants are fixed by the analysis, independently of the input
works and speeds.

\begin{lemma}[Approximate threshold test]\label{lem:12.3}
For a specified $0<\varepsilon<1$, there is a deterministic test of a
threshold $T$ in $\widetilde O_m(n+\varepsilon^{-(m-1)})$ time that
accepts whenever $T\ge\OPT$, and whose every acceptance returns a
schedule with makespan at most $(1+\varepsilon/4)T$.
\end{lemma}

\noindent\textbf{Procedure, starting with the original jobs.}
\begin{enumerate}
\item Reject if $P>\sum_i t_i$ or $\max_jp_j>t_1$. Otherwise apply
Lemma~\ref{lem:12.2}. If no grouped or retained job remains, assign the
residual set to the fastest machine and accept.
\item Apply Lemma~\ref{lem:integer-normalization}, retaining the grouping
records, the class scales $\alpha$, and the capacities $t'_i$.
\item For each nonempty class compute a complete-profile list at
capacities $t_i^{(\alpha)}$, multiply its coordinates by $\alpha$, and
restore absent machine coordinates as exactly zero.
\item Project each class list onto machines $2,\ldots,k$ and round
coordinate $i$ down in units $\theta t'_i$. Merge the lists by
convolution on this common grid. Restrict each input list and each
intermediate result to $0\le x_i\le(1+\eta)t'_i$ for $i\ge2$.
At the root put
\[
 P''=\sum_j\alpha(j)p''_j,
 \qquad x_1=\max\left\{0,P''-\sum_{i=2}^k x_i\right\},
\]
and retain only points with $x_1\le(1+\eta)t'_1$.
\item If no point survives, reject. Otherwise recover one stored
assignment, restore the original works, unpack the grouped jobs, add
the residual set to machine one, and return the resulting schedule.
\end{enumerate}
An empty original job list is accepted immediately. Each class witness
assigns all jobs of that class, and different classes contain disjoint
jobs. The filtering margins preserve required representatives; their
completeness and soundness are proved in Section~\ref{sec:reduction}.

\section{Normalized profiles and the induction}
\label{sec:normalized}

Section~\ref{sec:instance-normalization} has reduced a threshold test to classes of integer jobs. We now specify the profile algorithms called on those classes and on their recursive subsets. Keep the original ambient $m$ and the constant $C_m=m^2$ fixed. The normalized input consists of $N\le C_mu$ indexed jobs with integer works in $[u,2u)$, as established by Lemma~\ref{lem:integer-normalization}. If $P$ is their total work, then
\[
 P<2Nu\le2C_m u^2.
\]
Every coordinate of a work profile is at most $P$, because no assignment uses more than the total work on one machine. In the notation $O_d$ and $\widetilde O_d$ for internal subroutines, constants may also depend on the fixed $m$, including when $d<m-1$. They never depend on a workload or speed ratio.

For $d\ge1$, an \emph{admissible partial window} has $d$ explicit machines and a lower bound of the work profile of $\kappa u$ with
\begin{equation}\label{eq:1}
 \kappa_i\ge1,\qquad
 P:=\sum_jp_j\ge\frac{d+1}{d}\sum_{i=1}^d\kappa_i u.
\end{equation}

The inequality in~\eqref{eq:1} is an admissibility condition on the
partial problem. Lemma~\ref{lem:12.1} proves that a complete-profile box
with feasible lower endpoints produces such a window by omitting its
largest positive endpoint; it also treats zero coordinates.

Let \(c_d=1+\frac{1}{2d}\).
We must cover every physical partial profile in
$\prod_{i=1}^d[\kappa_i u,c_d\kappa_i u)$ with coordinate error
$\widetilde O_d(\kappa_i)$ and recoverable assignments. The parameter
$\kappa_i$ is a scale for the number of jobs on machine $i$, since every
job has work between $u$ and $2u$. Jobs not explicitly assigned belong
to the implicit machine when a complete schedule is required. Set
\[
 L=\max\{L_0,\lceil\log_2(u+2)\rceil\},
\]
with a sufficiently large dimension-dependent constant $L_0$.

\subsection{Solver contracts and dimension induction}
\label{sec:profile-induction}
The induction is simultaneous in the number of explicit machines,
over dimensions $0\le r\le m-1$. We use the following fully quantified
statements in that range.

\begin{description}[leftmargin=0pt,labelindent=0pt,itemsep=7pt]
\item[$R_r$ (normalized partial profiles).]
For $r\ge1$, for every normalized input $X$ with $N\le C_m u$ jobs and every admissible
window
$W=\prod_{i=1}^r[\kappa_i u,c_r\kappa_i u)$, a deterministic algorithm
constructs a list $\mathcal A$ with $\widetilde O_r(u^r)$ entries in
$\widetilde O_r(N+u^r)$ time. There are fixed computable constants
$K_r,a_r$ such that its errors are
$E_i=K_r\kappa_iL^{a_r}$ and the following two guarantees hold.
Every physical partial profile $w\in W$ has a representative
$x\in\mathcal A$ with $|x_i-w_i|\le E_i$ for each $i$.
Every $x\in\mathcal A$ has a stored physical partial-assignment witness
with profile $w'$ satisfying $|x_i-w'_i|\le E_i$ for each $i$.
The latter profile need not lie in $W$. Witness records permit recovery
of a selected assignment, without expanding an assignment at every
list entry. Any coordinate prescribed to be zero is omitted before the
call and restored as exactly zero.

\item[$C_r(A,t)$ (canonical sets).]
For every fixed $A\ge1$ and positive integer $t$, put
$\delta=1/(uL^t)$. For every normalized input $X$ there is a constant
$B=B(r,A,t)$ and a deterministic construction of an explicitly listed
family $\mathcal F_X$ of indexed job subsets with the following
properties. Each set in the family has size at most $L^B$.
For every partial assignment $(J_1,\ldots,J_r)$ there is a replacement
$(J'_1,\ldots,J'_r)$ on pairwise disjoint job sets with
\[
 |\work{J'_i}-\work{J_i}|\le\delta\work{J_i}
 \qquad(1\le i\le r).
\]
An empty machine assignment remains empty. If $q_i=|J_i|$, then $J'_i$
is a disjoint union of at most $q_i/L^A+L^B$ members of $\mathcal F_X$.
The construction time and total number
$\sum_{S\in\mathcal F_X}|S|$ of listed job incidences are
$\widetilde O_r(N+u^r)$. The family can be restricted to targets below
prescribed coordinate work bounds. Its members are actual job subsets;
the accompanying table records retain physical witnesses for the
representatives used in their construction.
\end{description}

For $r=0$, $R_0$ returns the single empty-coordinate vector and $C_0$
returns the empty family, both in constant time without scanning or
copying the input subset. All constants in these statements may depend
on the fixed ambient $m$; the canonical-family constants may also depend
on the fixed requested exponents $A,t$.

At dimension $d$, assume both statements in every dimension $r<d$ for
every fixed requested precision exponent. First prove $C_d(A,t)$ for
every fixed $A,t$ in Lemma~\ref{lem:7.1}. Then prove $R_d$ in
Proposition~\ref{prop:11.3}. Lemma~\ref{lem:12.1} converts $R_d$ into a
complete-profile algorithm on $d+1$ machines without invoking $C_{d+1}$.
Lemma~\ref{lem:5.1} then supplies relative lists in dimension $d$ for
use at higher dimensions. Thus the construction of $C_d$ uses relative lists only in dimensions
$r<d$; dimension-$d$ relative lists become available only after $R_d$
has been proved. The complete-profile and relative-list reductions below
are conditional statements, so proving them here does not assume the
profile solver being constructed. Every precision adjustment below
increases only a fixed power of $L$ and introduces no dependence on
ratios of coordinate targets.

\subsection{Complete and relative profiles}
\label{sec:complete-relative}

\begin{lemma}[Complete profiles from partial windows]\label{lem:12.1}
Fix $1\le h\le m$ and assume $R_r$ for every $0\le r<h$.
Let $N\le C_m u$ jobs have integer works in $[u,2u)$ and let
$t_1,\ldots,t_h\ge0$ be capacities of order $O_m(u^2)$.
There is a deterministic two-sided approximation to every complete work
profile in $\prod_{i=1}^h[0,t_i]$ with error
$\widetilde O_m(t_i/u)$ in coordinate $i$, in
$\widetilde O_m(N+u^{h-1})$ time. Zero-capacity coordinates are exact.
The output has the same size bound and admits physical recovery.
\end{lemma}

\begin{proof}
We use the complete-to-partial reduction of Chen et al.\
\cite[Appendix~C, proof of Lemma~3.4]{chen2027} using the partial-profile algorithms
assumed in the hypothesis. The one-machine case returns the single profile
$(P)$ if $P\le t_1$ and the empty list otherwise.
For $h\ge2$ put $c=(2h-1)/(2h-2)$. Cover each capacity interval by $[0,u)$ and
geometric intervals $[\kappa u,c\kappa u)$, with
$\kappa=1,c,c^2,\ldots$ and lower endpoint at most $t_i$. Enumerate
their Cartesian products. There are $O_m(\log^h(u+2))$ choices.
A coordinate below $u$ contains no job, so remove that machine
exactly. If no machine remains, retain the all-zero profile precisely
when the job list is empty; otherwise discard the box. If one machine
remains, assign all jobs to it and test this unique full profile
against the box directly.

Suppose $d+1\ge2$ machines receiving positive work remain, and reorder
their lower endpoints as $\kappa_1\le\cdots\le\kappa_{d+1}$.
Discard the box if $\sum_i\kappa_i u>P$. Otherwise
\[
 P\ge\sum_{i=1}^{d+1}\kappa_i u
 \ge\frac{d+1}{d}\sum_{i=1}^d\kappa_i u.
\]
The first $d$ coordinates therefore define an admissible partial
window, and $c\le1+1/(2d)$. Apply the assumed algorithm $R_d$,
where $d<h$. If $x$ is a partial representative,
restore its omitted coordinate by
\[
 x_{d+1}=\max\left\{0,P-\sum_{i=1}^d x_i\right\}.
\]
For any physical preimage or target, its omitted work is nonnegative,
so clipping at zero cannot increase the error. That error is at most
the sum of the explicit coordinate errors. The omitted endpoint is
the largest; hence this sum is $\widetilde O_m(\kappa_{d+1})$.
For each coordinate $\kappa_i u\le t_i$, so every error is
$\widetilde O_m(t_i/u)$. Restore the removed zero coordinates and
the original order, and retain only profiles in the requested box
expanded by these errors. Completeness and soundness follow from
the two-sided partial-profile guarantees. The number of boxes is
logarithmic and their dimension at most $h-1$.
\end{proof}

\begin{lemma}[Relative lists from lower-dimensional profiles]\label{lem:5.1}
Assume the normalized complete-profile algorithm on $r+1$ machines
has time bound $\widetilde O_r(N+u^r)$ and the two-sided additive
guarantees of Lemma~\ref{lem:12.1}. For every fixed positive integer $t$,
one can construct in the same soft running time a relative list for all
partial profiles on $r$ explicit machines: every physical profile has
a representative, and every representative has a physical preimage,
with relative error at most $1/(uL^t)$ in each positive coordinate.
Zero coordinates remain exactly zero. The list has
$\widetilde O_r(u^r)$ entries and supports deferred physical recovery.
\end{lemma}

\begin{proof}
Enumerate the coordinates that are zero and dyadic intervals
$[a_i,2a_i)$ for the positive work coordinates, from $u$ to $2Nu$.
For a fixed choice use the interval upper endpoints as explicit
capacities and total work as the implicit capacity. Obtain a complete
profile list and omit the implicit coordinate. Retain representatives
in the chosen intervals expanded by the oracle's certified errors.
Force a zero coordinate by removing that explicit machine before
the oracle call and restoring zero afterward.

Choose the oracle accuracy so that its error $E_i$ is at most one
quarter of each positive lower endpoint and is sufficiently small
compared with $a_i/(uL^t)$. For example, with
$\delta=1/(uL^t)$, the bound $E_i\le\delta a_i/4$ suffices.
A retained proxy is at least $a_i-E_i$, and its physical preimage is
at least $a_i-2E_i\ge a_i/2$. Thus the absolute error becomes a
relative error of at most $\delta$ both for a target in the chosen
window and for the stored physical preimage. Every positive profile
belongs to some enumerated window, so the union covers all profiles
and retains the reverse guarantee.

To obtain the required accuracy from the normalized solver, multiply
all integer works and capacities by the same integer factor
$q=L^{O_r(1)}$ and use internal normalization parameter $u'=qu$.
The works now lie in $[u',2u')$, the job count still satisfies the
inherited bound, and capacities remain $O_m((u')^2)$. Dividing the
oracle's output by $q$ reduces its absolute errors by this factor.
Choosing its fixed exponent large enough gives the preceding error
bound. Since $\log(u'+2)=O_r(L)$, this scaling and the logarithmically
many interval choices change the running time and output size only
by logarithmic factors. All encodings remain polynomially bounded
in $u$ up to these factors. For $r=0$, return the empty-coordinate
vector directly.
\end{proof}

\subsection{Grid normalization and error composition}
\label{sec:5.1}\label{sec:normalization}

A dynamic-programming table here is a finite list of representatives
and their witness records. A mixed table stores some coordinates
exactly and others approximately; Section~\ref{sec:mixed} constructs
these tables. An initial list is a leaf table. A binary merge tree
combines two disjoint physical inputs at each internal node. We call
the stored collection of leaf and intermediate outputs the archive.
Each merge uses only its two current child tables. These definitions
let us specify the grid rules before constructing the tables.

Fix a positive integer $U$, the grid resolution. A relative
lower-dimensional list need not initially use the grid of its parent
mixed table. A dyadic scale is a power of two. For a positive leaf
coordinate $y$, define
\[
 K(y)=2^{\lfloor\log_2y\rfloor},\qquad
 Q_U(y)=\frac{K(y)}{U}\left\lfloor\frac{Uy}{K(y)}\right\rfloor,
 \qquad Q_U(0)=0.
\]
Use the same integer $U$ in every table of one construction, and
normalize each leaf option before storing it. Since
$K(y)\le y<2K(y)$,
\[
 0\le y-Q_U(y)<K(y)/U\le y/U,
 \qquad K(y)\le Q_U(y)<2K(y).
\]
Thus normalization preserves the dyadic scale and every zero
coordinate. A leaf coordinate at scale $K$ has an integer index in
$[U,2U)$ on the common grid $K/U$. This rounding adds $O(1/U)$
relative error, which is absorbed by the prescribed precision.
Reading and normalizing all lower-list outputs in a batched call
costs $\widetilde O_d(Nu^r)$; Lemma~\ref{lem:6.1} includes this in
the cost of the lower-dimensional calls.

At a merge, fix the two input scales in one coordinate and let $K$
be the larger positive scale. Rounding both inputs in units $K/U$
produces a nonzero sum in $[K(1-1/U),4K]$. Its own dyadic scale is
between $K/2$ and $4K$. Rounding the sum to its own grid therefore
identifies at most four raw indices per normalized output within
any fixed output scale. There are constantly many output scales per
input-scale pair and logarithmically many scale pairs. In fixed
dimension the multiplicity is still constant per raw product.
Consequently, the number of unrounded outputs inspected in a full
convolution is at most a constant times the number of normalized
outputs for that scale pair.

\paragraph{Error composition in a mixed table.}
Fix one coordinate. Let $v_1,v_2\ge0$ be physical works with proxies
$(1-\eta)v_j\le x_j\le(1+\eta)v_j$. The same calculation applies to
coverage of a target pair. If $x_1+x_2>0$, let $K$ be the larger
positive input scale. Since $x_1+x_2\ge K$, rounding both inputs
down to multiples of $K/U$ loses less than $2K/U$, at most
$2(x_1+x_2)/U$. Rounding their sum to its own dyadic grid loses
less than $1/U$ of that intermediate sum. The resulting proxy $z$
therefore satisfies
\[
 (1-3/U)(x_1+x_2)\le z\le x_1+x_2.
\]
The upper relative error remains at most $\eta$. The inequality
$(1-3/U)(1-\eta)\ge1-\eta-3/U$ gives the lower bound, so $z$
approximates $v_1+v_2$ relatively within $\eta+3/U$.
A leaf normalization adds at most $1/U$ to its relative error.
For a tree of height $H$, an initial relative error $\eta_0$
therefore becomes at most
\[
 \eta_0+(3H+1)/U.
\]
The bound depends on height, not on the number of leaves. Merging
zero with zero returns zero; for $U\ge4$, a positive coordinate
stays positive. Only normalized supports enter the archive. Raw
convolution outputs select predecessor records and are charged
through the bounded normalization multiplicity above.

Deduplication preserves the proxy and chooses one of its physical
preimages. If the same positive proxy approximates a target work
$v$ and a chosen physical work $v'$ within relative error $\eta<1$,
then
\[
 \frac{1-\eta}{1+\eta}v
 \le v'\le\frac{1+\eta}{1-\eta}v,
 \qquad |v'-v|\le\frac{2\eta}{1-\eta}v.
\]
For a desired final relative error $0<\delta\le1/2$, require the
mixed-table error to be at most $\delta/16$ and the subsequent
lower-dimensional canonical replacement error to be at most
$\delta/4$. Their composition is less than $\delta$. This provides
an explicit precision margin for the target-to-proxy-to-witness
step in Lemma~\ref{lem:7.1}. Every error is measured against its
own coordinate's work; no ratio between two machine workloads
enters these inequalities.

\paragraph{Window boundaries require an error margin.}
Suppose a target window is $W=\prod_i[a_i,b_i)$ and proxies have
known absolute error bounds $E_i$. Retain every proxy in the
expanded window
\[
 W^{+E}=\prod_i[\max\{0,a_i-E_i\},b_i+E_i].
\]
Every target in $W$ retains its guaranteed representative. Soundness
is preserved because every retained point already has a physical
witness; that witness need not lie in $W$, as allowed by the
two-sided approximation definition. For example, work $100$ in
$[100,125)$ may be represented by proxy $99$ with certified error
$1$. Filtering to the original interval would remove it, whereas
filtering to $[99,126]$ retains it.

For an admissible partial window, $E_i=\widetilde O_d(\kappa_i)$.
After quantization in units $\kappa_i$, the expanded coordinate
has $O(u+E_i/\kappa_i)=\widetilde O_d(u)$ positions. Thus expansion
preserves the $\widetilde O_d(u^d)$ size and time bounds. Apply the
same rule when retaining the dense reserve's merged proxy set
before extension. In Lemma~\ref{lem:5.1}, choosing each positive
window's error to be at most one quarter of its lower endpoint
keeps both retained proxies and their physical preimages bounded
below by a constant fraction of that endpoint, justifying the
conversion from additive to relative error.

\subsection{The normalized profile algorithm}\label{sec:11.1}
Fix an admissible dimension-$d$ window
$W=\prod_{i=1}^d[\kappa_i u,c_d\kappa_i u)$ on a normalized input $X$.
The algorithm below is the procedure for $R_d$ whose correctness is
proved in Proposition~\ref{prop:11.3}.
At dimension $d$, all recursive profile calls use dimensions $r<d$;
the induction in Section~\ref{sec:normalized} specifies their guarantees.
The following subroutines are proved in the later sections. Every call
returns physical witness records together with its numerical output.

\paragraph{Subroutine contracts.}
The batched construction of Lemma~\ref{lem:10.1} takes pairwise
disjoint current groups and coordinate budgets $c_i u$, subject to
\[
 \ell=O_d(u),\qquad
 \ell\max\{1,c_i\}\le L^{O_d(1)}\kappa_i\quad(1\le i\le d).
\]
These are the conditions of \eqref{eq:9}.
In $\widetilde O_d(N+u^d)$ time it either constructs the
canonical families needed for all these groups, or selects a fixed
physical reserve $J'$ of work at most $P/(2d+2)$. In the second outcome,
the sum of its stored profile sets represents an axis grid with upper
corner at most $\kappa u$, sides greater than $2u$, coordinate spacings
at most $\kappa_i$, and coordinate error
$\widetilde O_d(\kappa_i)$.

For completed canonical families, Lemma~\ref{lem:8.2} constructs one
partition of each group that serves every target assignment within the
current coordinate budgets: each target has a nearby, jointly realizable
representative whose work in
either part is at most
$(1/2+L^{-2})w_i+Du$ in coordinate $i$.
Fix the requested precision exponent $t$, the sufficiently large
canonical-family exponent $A$, and a fixed exponent $\beta$ large
enough that, with $D=L^\beta$, the quantity $Du$ bounds the additive
work term uniformly over all current groups. These choices depend only
on the fixed dimension and precision
parameters. The same $D$ is used throughout the call.

When one machine has a job-count bound that is a fixed power of $L$,
the final-table alternative of Lemma~\ref{lem:10.1} either supplies the
same type of reserve or constructs mixed tables of total size
$\widetilde O_d(u^d)$. Lemma~\ref{lem:11.1} merges these tables, with
coordinate error $\widetilde O_d(\kappa_i)$, and may select a new
reserve. Lemma~\ref{lem:11.2} extends a stored grid representation to
the whole window by adding prefixes of jobs outside its reserve.
None of these calls needs an explicit basis of the grid.

\paragraph{Control flow.}
The budget $c_i u$ bounds the work of the maintained representative on
machine $i$ within each current group.
\begin{enumerate}
\item Start with the single input group $X$ and set $c_i=c_d\kappa_i$.
\item If some $c_i\le4D$, go to Step~4. Otherwise apply the batched
canonical construction to the current groups. On its dense outcome,
merge the selected reserve sets, extend the resulting stored grid
representation using jobs outside its reserve, and return the target
list with its certified error margin.
\item If all canonical families were completed, compute their
deterministic balanced partitions. Replace every group by its two
parts, discard empty groups, and set
$c_i\leftarrow(1/2+L^{-2})c_i+D$. Return to Step~2.
\item Choose a coordinate of minimum $c_i$. A partial assignment with
work at most $c_i u$ there uses at most $\lfloor c_i\rfloor$ jobs.
Use this coordinate as the count-bounded machine and construct the
final mixed tables, taking the table parameter $b$ larger than that
count bound and applying the aggregate stopping rule. Merge the
resulting tables or the selected reserve sets. If a grid is represented
after merging, whether from the final-table outcome or from a new
selection, extend the most recently selected grid using jobs outside
its reserve. Otherwise keep the merged target list. Quantize at the target
error scales and retain the target window expanded by the certified
errors, as specified in Section~\ref{sec:5.1}.
\end{enumerate}
Every branch decision uses the sizes of tables actually computed.
The same constructed partition serves every target in the window,
although its representative assignment may depend on the target.
Proposition~\ref{prop:11.3} proves that the budgets satisfy
\eqref{eq:9} at every call, that the loop has $O_d(\log u)$ stages,
and that its accumulated errors and total running time satisfy $R_d$.

\section{Exact counts and approximate work in one table}
\label{sec:mixed}

Fix a set $X$ of indexed jobs whose integer works lie in $[a,a+\lambda)$.
Let $A\subseteq\{1,\ldots,d\}$ be a nonempty set of $a_0$ explicit machines,
and put $r=d-a_0$. We impose a bound $b=L^{O_d(1)}$ on the total number
of jobs assigned to machines in $A$. A table entry records the counts $q_i$
and exact works $w_i$ for $i\in A$, together with approximate works on the
remaining $r$ machines. The construction adapts the perfect-hashing bucket
method in Chan's proof of Lemma~3.3~\cite{chan2026}; the lower-dimensional
calls below preserve disjointness between jobs assigned to different machines.

\begin{lemma}[Mixed table construction]\label{lem:6.1}
Assume $R_j$ for every $0\le j\le r$. There is a table construction that covers every partial
assignment assigning at most $b$ jobs in total to machines in $A$.
Every entry has a physical witness, assigns at most $b^2$ jobs to machines
in $A$, and approximates the other work coordinates to any prescribed
relative accuracy $1/(uL^c)$, where $c$ is fixed. The jobs assigned to
machines in $A$ in any stored witness can be listed with a logarithmic-factor
cost per entry. For each fixed collection of dyadic scales of the remaining
work coordinates, the support occupies at most
\begin{equation}\label{eq:2}
 L^{O_d(1)}(\lambda+1)^{a_0}u^r
\end{equation}
positions. Calls to lower-dimensional routines cost
$\widetilde O_d(|X|u^r)$ in total. The additional convolution cost is
soft-linear in the total number of distinct intermediate support entries
recorded by the construction.
\end{lemma}

\begin{proof}
For each separating map from Lemma~\ref{lem:4.4}, partition $X$ into
$b^2$ buckets. A bucket $B$ offers the following options. It may assign no
job to a machine in $A$, using a relative $r$-coordinate profile list on
$B$. Alternatively, for each job $x\in B$ and each $i\in A$, it may assign
$x$ to $i$ and use the relative list on $B\setminus\{x\}$. Obtain these
lists from Lemma~\ref{lem:5.1}. Every option uses each physical job at most
once. Before archiving or merging an option, round every positive approximate
coordinate to its dyadic grid $K/U$, with the same integer $U=uL^{c'}$
throughout the construction and a sufficiently large fixed exponent $c'$;
preserve zero exactly. Section~\ref{sec:normalization} specifies this normalization and its
error bound. There are $O_d(|B|+1)$ lower-dimensional calls per nonempty
bucket. An empty bucket contributes only the zero vector and needs no call.

Merge the bucket sets in a balanced binary tree. Retain the counts $q_i$
and exact deviations $w_i-aq_i$ for $i\in A$. For every other coordinate,
separate zero from the positive dyadic work scales. For a pair of scale
buckets, let $K_i$ be the larger positive scale and round both inputs down
in units $K_i/U$. A positive sum is at least a constant times $K_i$, so
this rounding has relative loss $O(1/U)$. There are only logarithmically
many merging levels. The initial relative-list errors and the composition
bound of Section~\ref{sec:normalization} give the requested final accuracy after choosing $c'$
large enough.

Record the union of the normalized leaf, intermediate, and final supports,
with predecessor records. Any intermediate point extends to a valid partial
assignment on $X$ by choosing the empty option in unused buckets. Thus every
recorded point has a physical witness on the original input. Normalize each
output to its own dyadic scale. Within a fixed pair of input scales and a
fixed output scale, this normalization identifies only a constant number
of raw indices per coordinate, as proved in Section~\ref{sec:normalization}. There are only
logarithmically many scale choices and polynomially many bucket steps in
$b$. Consequently the raw convolution output can be charged to the
normalized supports with only logarithmic overhead.

Each parent combines its two current child tables, which concern disjoint
buckets of the same separating map. An archived record identifies its
map and its bucket subtree, thereby fixing the jobs it may use. Counts
are at most $b^2$, and
\[
 0\le w_i-aq_i<b^2\lambda\qquad(i\in A).
\]
Every remaining coordinate has $O(U)$ normalized indices at a fixed scale.
These bounds prove~\eqref{eq:2}. Sparse convolution and the
witness construction of Lemma~\ref{lem:4.3} give the asserted support
accounting. To list only the jobs assigned to machines in $A$, traverse
their witness records and skip any branch whose count vector on $A$ is
zero. At most $b^2$ selected jobs and logarithmically many ancestors per job
are visited. Other machine assignments remain represented by their
predecessor records.

For completeness, fix a target assignment with at most $b$ jobs on machines
in $A$. Choose a separating map injective on those jobs. Each bucket then
contains at most one such job, so the target's restriction to that bucket
is represented by one of its options, together with the lower-dimensional
representative for the other machines. Merging the options produces a
representative of the target. Its counts and works on machines in $A$
remain exact.

Finally, summing $O_d(|B|+1)$ calls over the nonempty buckets and over all
maps gives $\widetilde O_d(|X|)$ calls. Each call costs
$\widetilde O_d(|B|+u^r)$. For $r\ge1$, the total input-formation term is
bounded by $\widetilde O_d(|X|^2)\le\widetilde O_d(|X|u^r)$ because
$|X|=O_d(u)$. For $r=0$ it is constant per option, as made explicit in
Claim~\ref{claim:6.2}. This proves the lower-dimensional cost bound.
\end{proof}

\paragraph{Upper work bounds.}
Suppose only targets with work at most $c_i u$ on machine $i$ are required.
Filter the lower-dimensional bucket options at twice this bound, allowing
their certified approximation error as in Section~\ref{sec:normalization}. Every option needed
for a target survives. Every coordinate of an intermediate table point is then bounded by $D_i u$.
For an exact coordinate, this follows because at most $b^2$ selected jobs
each have work below $2u$; for an approximate coordinate, it follows from
the filtered bucket options. Thus
\begin{equation}\label{eq:3}
 1\le D_i\le L^{O_d(1)}\max\{1,c_i\}.
\end{equation}
No clipping is performed after a merge. The polynomial dependence on $b$
in this bound contributes only logarithmic factors and is not iterated
across later partitioning rounds.

\begin{claim}[Input formation in dimension zero]\label{claim:6.2}
The cost of forming lower-dimensional bucket inputs is covered by
$\widetilde O_d(Nu^r)$, including $r=0$.
\end{claim}
\begin{proof}
When $r=0$, return the empty-coordinate vector in constant time. An option
stores only an occurrence index and its assigned machine; it neither copies
nor scans the bucket complement. When $r\ge1$, explicitly forming all
complements costs at most $\widetilde O_d(N^2)$. Since $N=O_d(u)$, this is
$\widetilde O_d(Nu^r)$. A persistent representation of subsets could avoid
copying, but is unnecessary for this bound.
\end{proof}

\section{A small-set representation for each machine}
\label{sec:canonical}

A \emph{canonical set} is a set of indexed jobs explicitly included in the
family used for balancing. Each machine's representative assignment will
be a disjoint union of such sets, with the number of sets controlled by
that machine's own job count. The value-interval tree below extends the
canonical-set construction of Chan~\cite[Lemma~2.4]{chan2026}, which uses
the divide-and-conquer subset-sum method of Koiliaris and Xu~\cite{koiliaris2019}.

\begin{lemma}[Joint canonical family with separate coordinate bounds]
\label{lem:7.1}
Fix $d$, a desired exponent $A\ge1$, and a relative error
$\delta=1/(uL^t)$ for a fixed positive integer $t$. Assume $R_r$ and $C_r$
for every $r<d$. There are a constant $B=B(d,A,t)$ and a deterministic
construction of an explicitly listed family $\mathcal F_X$ of subsets of
$X$ with the following properties.
\begin{enumerate}
 \item Every member has size at most $L^B$.
 \item Every partial assignment $(J_1,\ldots,J_d)$ has a replacement
 $(J'_1,\ldots,J'_d)$ consisting of pairwise disjoint sets, such that
 empty machine assignments remain empty and
 \[
  |\work{J'_i}-\work{J_i}|\le\delta\work{J_i}\qquad(1\le i\le d).
 \]
 \item If $q_i=|J_i|$, then $J'_i$ is a disjoint union of at most
 \begin{equation}\label{eq:4}
  q_i/L^A+L^B
 \end{equation}
 members of $\mathcal F_X$.
 \item The construction time and total number of listed incidences are
 $\widetilde O_d(N+u^d)$.
\end{enumerate}
The family may be restricted to assignments below prescribed coordinate
work bounds. Inputs consisting of one job and zero work coordinates are included.
\end{lemma}

\begin{proof}
It suffices to fix the set of machines receiving positive work and the
dyadic work intervals $[\kappa_i u,2\kappa_i u)$, ordering their lower
endpoints increasingly. Take the union over the logarithmically many
interval choices and the constantly many sets of active machines.
Assignments on fewer than $d$ active machines can also be treated by the
lower-dimensional construction.

First fix the accuracies of all lower-dimensional calls so that their
relative errors are at most $\delta/64$, as required by Section~\ref{sec:normalization}.
Let $B_*\ge1$ bound the finitely many constants $B(r,A+10,t+6)$ for $r<d$,
increasing the precision exponent further if necessary. Define successively
\[
 S_j=\sum_{h<j}g_h,\qquad
 \beta_j=S_j+A+20,\qquad
 g_j=\beta_j+B_*+A+30\quad(1\le j<d),
\]
and set $\beta_d=S_d+A+20$. Choose the first $j<d$ satisfying
\[
 \kappa_{j+1}>\kappa_jL^{g_j};
\]
if none exists, set $j=d$. Apply the exact-count construction to machines
$1,\ldots,j$, with $b=\lceil L^{\beta_j}\rceil$. Each job has work in
$[u,2u)$, so the dyadic intervals imply
$\kappa_i/2\le q_i\le2\kappa_i$. Let $K=\sum_{i=1}^j q_i$ be the
number of target jobs assigned to the first $j$ machines. For each such
machine,
\begin{equation}\label{eq:5}
 K\le C_dq_iL^{S_j},
\end{equation}
where $C_d$ is a constant depending only on $d$. For every remaining machine,
\begin{equation}\label{eq:6}
 q_i\ge K L^{g_j}/C_d.
\end{equation}
Indeed, the first inequality follows by multiplying the preceding gap
bounds, and the second follows from the gap immediately after machine $j$.
When $j=d$, no use of~\eqref{eq:6} is required.

Build a binary value tree by bisecting the integer interval $[u,2u)$ at
integer midpoints until each interval contains one integer. Use this same
tree for every physical job group. Its depth is $O(\log(u+2))$, and its
intervals at a fixed depth are disjoint. At every nonsingleton interval
containing jobs, compute the table from Lemma~\ref{lem:6.1}. Include in
$\mathcal F_X$ the sets assigned to each of machines $1,\ldots,j$ in
every table witness. For each separating map, each nonempty bucket, and
each choice of either no selected job or one job assigned to a machine
among $1,\ldots,j$, also include the recursively constructed family $C_r$
on the remaining bucket, where $r=d-j$. Request exponent $A+10$ and
sufficiently small relative error. These families are computed for all
options, independently of which table witness is later selected.

At a singleton value, order its occurrences and partition that order into
fixed blocks of size at most $b_0=\lceil L^{A+20}\rceil$. Include every
subinterval of each block. Any assignment of equal-valued jobs can be
permuted so that the jobs assigned to each machine are consecutive.
Machine $i$ then uses at most $q_i/b_0+2$ block intervals. The machine
assignments remain disjoint. This treats repeated values without constructing
an expensive table for every occurrence.

To prove coverage, fix a target assignment and traverse the value tree.
At a nonsingleton interval, stop when at most $b$ target jobs there are
assigned to machines $1,\ldots,j$; otherwise visit both children. At any
depth, at most $K/(b+1)$ nodes can require a split. Thus the number $h$ of
terminal nodes, including singleton nodes, satisfies
\[
 h=O_d((K/b+1)L).
\]
At each nonsingleton terminal choose the mixed-table representative. Its
counts and works on the first $j$ machines are exact, and its remaining
works have the specified relative accuracy. Its selected jobs on machines
$1,\ldots,j$ and its bucket choices determine the relevant witness
records; the construction need not expand the other machine assignments.

Within each used bucket, replace the remaining-machine witness by its
inductive canonical replacement on the bucket with the selected exact-count
job, if any, removed. Such a replacement cannot use that removed job or
jobs from another bucket. Different terminal value intervals are also
disjoint. Therefore the resulting replacement is a physically realizable
partial assignment. At a terminal node, both the target and the selected
physical witness approximate the same proxy to relative error at most
$\delta/16$. Their works differ by at most
$(\delta/8)/(1-\delta/16)$ times the target work. The inductive replacement
contributes at most $\delta/4$ times the witness work. The composition
estimate of Section~\ref{sec:normalization} bounds the total by $\delta$. Adding the errors
over disjoint terminal intervals preserves this coordinatewise relative
bound. Positive works, and hence job counts, change by at most a constant
factor.

For a machine among $1,\ldots,j$, each nonsingleton terminal contributes
at most one listed set. Across singleton terminals, there are at most
$q_i/b_0$ whole blocks and two end pieces per terminal. Thus its piece count is
\[
 O_d((K/b+1)L)+q_i/b_0\le q_i/L^A+L^{O_d(1)},
\]
using~\eqref{eq:5}, the definition of $\beta_j$, and
a sufficiently large $L_0$. For a remaining machine, sum the inductive
piece bounds over at most $hb^2$ bucket calls. Its total piece count $h_i$
satisfies
\begin{align*}
 h_i
 &\le C_dq_i/L^{A+10}
       +C_d(K/b+1)Lb^2L^{B_*}+q_i/b_0+C_dh\\
 &\le C_dq_i/L^{A+10}
       +C_dK L^{\beta_j+B_*+1}
       +L^{2\beta_j+B_*+O_d(1)}+q_i/b_0+C_dh\\
 &\le q_i/L^A+L^B.
\end{align*}
The last inequality uses~\eqref{eq:6} and
$g_j=\beta_j+B_*+A+30$. Choose $B$ larger than all displayed additive
exponents and every member-size exponent. The induction is well founded:
$B_*$ uses only smaller dimensions, even though the requested exponent
there is $A+10$.

For the running time, at a fixed value-tree depth the occupied nonsingleton
intervals have disjoint interiors. If $\lambda_I$ is the length of interval
$I$, then
\[
 \sum_I(\lambda_I+1)^j=O_d(u^j+N).
\]
Lemma~\ref{lem:6.1} bounds their total table cost by
$\widetilde O_d(u^{j+r}+Nu^r)=\widetilde O_d(u^d)$. At that depth
there are $\widetilde O_d(N)$ bucket options; every lower relative list
or canonical family costs $\widetilde O_d(u^r)$, since its input size is
$O_d(u)$ when $r\ge1$, and the case $r=0$ is constant time.
As $r=d-j\le d-1$ and $N=O_d(u)$, these calls also fit the same bound.
There are logarithmically many depths, maps, and work windows. Listing
the witness sets for machines $1,\ldots,j$ adds only powers of $L$.
The singleton-block families have $\widetilde O_d(N)$ total incidences.
This proves the construction and incidence bounds.
\end{proof}

\paragraph{Why one common gap exponent is insufficient.}
The mixed table uses $b^2$ buckets. The additive piece count for a machine
beyond the first $j$ includes a term of order $Kb$ times logarithmic
factors. The gap after machine $j$ must dominate this term, while $b$
must dominate the ratios within the first $j$ machines. Choosing the
same gap exponent at every position can make these two requirements
circular. The successive exponents $g_j$ explicitly avoid that dependency;
they affect only dimension-dependent powers of logarithms.

\section{Deterministic balanced partitions}
\label{sec:balanced}

Weighted halvers, which balance the work of a representative subset,
are defined and constructed by Chan~\cite[Definition~3.4 and Lemma~3.7]{chan2026}.
His approach develops the partitioning principle underlying Bringmann's
randomized subset-sum algorithm~\cite{bringmann2017}. The next lemma is a
bit-decomposition implementation of weighted balancing for the bounded
integer works used here. Its cardinality primitive is
Theorem~\ref{thm:4.5}, with the original discrepancy construction due to
Chazelle~\cite[Theorem~1.2]{chazelle2000} and the incidence-sensitive
running-time refinement given by Chan~\cite[Lemma~2.3]{chan2026}.

\begin{lemma}[Weighted discrepancy from the cardinality primitive]
\label{lem:8.1}
Let $\mathcal F$ be an explicitly listed family of nonempty sets of indexed
jobs, each of size $L^{O_d(1)}$, whose integer works lie in $[u,2u)$.
Writing $I=\sum_{S\in\mathcal F}|S|$, a deterministic partition
$X=X'\mathbin{\dot\cup}X''$ can be constructed in
$\widetilde O_d(|X|+I)$ time such that
\[
 \left|\work{S\cap X'}-\frac12\work{S}\right|
 \le C u\sqrt{|S|\log\bigl((|\mathcal F|+2)\log(u+2)\bigr)}
 \qquad(S\in\mathcal F)
\]
for an absolute constant $C$. For the polynomial-size families considered
here, the logarithmic factor inside the square root is $O_d(L)$.
\end{lemma}

\begin{proof}
For each $S\in\mathcal F$ and each binary digit position $h$ occurring in
a job work, form
\[
 S_h=\{j\in S:\text{the $h$th binary digit of $p_j$ is $1$}\}.
\]
Omit empty sets and apply Theorem~\ref{thm:4.5} to the resulting family.
Multiply the discrepancy for $S_h$ by $2^h$ and add over $h$.
Since $\sum_h2^h<4u$ and $|S_h|\le|S|$, the absolute work discrepancy is
at most
\[
 4C u\sqrt{|S|\log(|\mathcal F|\log u+2)}.
\]
Absorb the constant into $C$. The number of listed incidences increases
by only $O(\log(u+2))$; the set sizes remain $L^{O_d(1)}$, so the
cardinality primitive has the claimed soft-linear cost. If the expanded
family is empty, any partition suffices.
\end{proof}

\begin{lemma}[Balanced partition for work]\label{lem:8.2}
For a sufficiently large fixed exponent $A$, the family of
Lemma~\ref{lem:7.1} supplies a deterministic partition with the following
property. Every partial assignment of work $w_i$ on machine $i$ has a
replacement on pairwise disjoint job sets whose work differs in each
coordinate by relative error at most $1/(uL^t)$, and whose work assigned
to machine $i$ within either part of the partition is at most
\begin{equation}\label{eq:balanced-partition}
 (1/2+L^{-2})w_i+D u,\qquad D=L^{O_d(1)}.
\end{equation}
The same $D$ works for every assignment on this input. Its fixed exponent
may depend on the requested precision exponent $t$.
\end{lemma}

\begin{proof}
Discard empty members of the canonical family, apply Lemma~\ref{lem:8.1}
to the remaining family, and replace a target assignment using
Lemma~\ref{lem:7.1}. The replacement set on machine $i$
has at most $h_i\le q_i/L^A+L^B$ canonical pieces and total count
$q'_i\le3q_i$. Let their sizes be $n_1,\ldots,n_{h_i}$. The discrepancies
add in absolute value, and Cauchy--Schwarz gives
\[
 \sum_{j=1}^{h_i}\sqrt{n_j}
 \le\sqrt{h_i\sum_{j=1}^{h_i}n_j}
 =\sqrt{h_iq'_i}.
\]
Therefore the total discrepancy in work is bounded by
\[
 C u\sqrt{h_iq'_iL}
 \le C'u\left(q_i/L^{(A-1)/2}+\sqrt{q_iL^{B+1}}\right).
\]
Choose $A$ large enough that the first term is at most a sufficiently small
constant times $w_i/L^2$, using $q_i u\le w_i$. Apply the inequality
$2\sqrt{xy}\le x+y$ with a factor $L^{-2}$ to the second term.
After increasing the fixed exponent of $D$, the sum is at most
$w_i/(2L^2)+D u$. The relative replacement error is absorbed into the
remaining $w_i/(2L^2)$ margin by increasing $L_0$ and the internal
precision exponent. The complementary part has the same discrepancy
bound. An originally empty machine assignment remains empty.
\end{proof}

\section{Density selection on a fixed set of jobs}\label{sec:9}\label{sec:density}

The following statement isolates the additive-combinatorial part of the
batched construction. Its frequency argument is the one used by Chen
et al.~\cite[Lemma~5.6]{chen2027}; we include the proof with the physical
reserve and coordinate bounds needed here. In the statement, $w_j$ is the
work of the entire physical group, not just the jobs selected by an
individual profile.

\begin{lemma}[Density selection with physical reserves]\label{lem:9.1}
Let $T_1,\ldots,T_\ell\subseteq\prod_{i=1}^d\{0,\ldots,M_i\}$ contain
zero and be axis-projection closed. Let $\gamma_i>0$, put
$S_j=\gamma T_j$, where multiplication is coordinatewise, and suppose
\[
 M_i\ge u,\qquad M_i\gamma_i>2u,\qquad
 S_j\subseteq\prod_{i=1}^d[0,D_i u].
\]
Give the groups nonnegative weights $w_j$ with $\sum_jw_j\le P$. Set
\[
 V=\prod_{i=1}^d(M_i+1),\qquad
 F=\max_i\frac{V}{M_i+1},\qquad
 H=1+\lceil\log_2(\ell+2)\rceil,
\]
and choose
\[
 R\ge\max\left\{2d+2,\max_i\frac{\ell D_i}{\kappa_i},1\right\},
 \qquad C_*=1+64d.
\]
If
\begin{equation}\label{eq:8}
 \sum_j|T_j|\ge4C_*RH^2\max\{V,\ell F\},
\end{equation}
there is a constructible selection $I'$ of physical groups with
$\sum_{j\in I'}w_j\le P/(2d+2)$ such that $\sum_{j\in I'}S_j$ contains
an axis grid. Its upper corner is at most $\kappa u$, its coordinate side
lengths exceed $2u$, and its coordinate spacings are at most $\kappa_i$.
Only the selection and stored sets need be constructed; an explicit grid
basis is unnecessary.
\end{lemma}

\begin{proof}
Write $Z=\sum_j|T_j|$ and sort the cardinalities as
$a_1\ge\cdots\ge a_\ell$. Since $\sum_{j=1}^\ell1/j\le H$, some $k$
satisfies $ka_k\ge Z/H$. The bound $a_k\le V$ and
\eqref{eq:8} imply $k\ge4C_*RH$, in particular $k\ge2R$.
Among these $k$ groups choose the $v=\lfloor k/R\rfloor$ lightest ones,
calling their indices $I'$. Then $v\ge k/(2R)$, and
\[
 \sum_{j\in I'}w_j
 \le\frac{v}{k}\sum_{j=1}^kw_j\le\frac{P}{R},
 \qquad
 \sum_{j\in I'}|T_j|\ge va_k\ge\frac{Z}{2RH}.
\]
Their real-coordinate sum lies in
$\prod_i[0,vD_i u]\subseteq\prod_i[0,\kappa_i u]$.

Apply the frequency argument directly in this rectangular universe.
A vector occurring in $f$ selected sets contributes $f$ to their total
cardinality. Group vectors by $2^h\le f<2^{h+1}$. Some frequency class
has $2^h$ times its cardinality at least
$\sum_{j\in I'}|T_j|/(2H)$. Put $q=2^h$ and let $B$ contain all
vectors occurring in at least $q$ selected sets. Then
\[
 q|B|\ge\frac{Z}{4RH^2}\ge C_*\max\{V,\ell F\}.
\]
Given any $q$ vectors of $B$, including repetitions, assign them
successively to distinct containing sets. At each assignment fewer than
$q$ sets have been used, whereas the next vector occurs in at least $q$
sets. Choosing zero in unused sets proves
$qB\subseteq\sum_{j\in I'}T_j$. Frequency thresholding preserves
axis-projection closure and zero.

Since $q\le v\le\ell$, we have $|B|\ge C_*F>F$. A set with coordinate
$i$ identically zero has at most $V/(M_i+1)\le F$ points. Thus each
coordinate is positive somewhere in $B$. We have $q|B|\ge C_*V$, so
Lemma~\ref{lem:4.8} gives a grid in $qB$ with at least $M_i$ steps of
positive integral size in coordinate $i$. Multiplying coordinate $i$ by
$\gamma_i$ gives a side of length at least $M_i\gamma_i>2u$. The whole
rescaled grid lies in $[0,\kappa_i u]$ in that coordinate, so its spacing
is at most $\kappa_i u/M_i\le\kappa_i$.

The selected groups themselves are the fixed reserve. All grid points lie
in their stored sumset. Subsequent sumset merging supplies a witness for a
selected workload vector without enumerating the grid itself.
\end{proof}

If a category has an inactive coordinate, then $Z\le\ell F$, so it
cannot satisfy \eqref{eq:8}. This proves the face assertion in
Lemma~\ref{lem:10.1}. In that application $M_i\ge u$, $\ell=O_d(u)$,
and $V=\widetilde O_d(u^d)$; hence $\ell F=O_d(V)$ and the stopping
threshold is $\widetilde O_d(u^d)$. A selected proxy with relative
soundness error $\eta\le1/2$ has physical-coordinate error at most
$\eta/(1-\eta)$ times its proxy coordinate. Summing over the selected
sets therefore gives error at most $2\eta\kappa_i u=O(\kappa_i)$ when
$\eta\le1/u$.

\section{Total cost across the job groups}\label{sec:10}\label{sec:aggregate}

Running the preceding construction independently on $\ell$ groups would
cost $\ell u^d$. This section is the second essential accounting step.

\begin{lemma}[Aggregate canonical construction]\label{lem:10.1}
Let $X_1,\ldots,X_\ell$ be disjoint physical groups, with total
$N=O_d(u)$ jobs, and suppose common work-count budgets $c_i$ satisfy
\begin{equation}\label{eq:9}
 \ell\le O_d(u),\qquad
 \ell\max\{1,c_i\}\le L^{O_d(1)}\kappa_i
 \quad(1\le i\le d).
\end{equation}
In $\widetilde O_d(N+u^d)$ time one can either construct the canonical
families needed for all groups and all profiles below $c_i u$, or obtain
stored profile sets on one fixed physical reserve $J'$ of work at most
$P/(2d+2)$ whose proxy sum contains a nonnegative axis grid with upper
corner at most $\kappa u$, sides greater than $2u$, and coordinate spacing
at most $\kappa_i$. Every stored point has a witness on its own group.
Adding these witnesses gives coordinate error $\widetilde O_d(\kappa_i)$
in the sum. The same alternative applies to the final mixed tables when
the number of jobs assigned to one machine is bounded by a fixed power
of $L$.
\end{lemma}

\begin{proof}
Use the output-recording implementation of Lemma~\ref{lem:6.1}. Across all
physical groups and all value nodes, the number of lower-dimensional
zero-or-one calls is $\widetilde O_d(N)$, not $\ell N$. For a split
with $r<d$ remaining machine coordinates, their total cost is
$\widetilde O_d(Nu^r)\subseteq\widetilde O_d(u^d)$. Subproblems in which
fewer than $d$ machines receive positive work can be completed outright:
their cost over $\ell=O_d(u)$ groups is at most
$\widetilde O_d(\ell u^{d-1})$. Singleton-value block families cost
$\widetilde O_d(N)$.

Only full-dimensional mixed-table supports need stopping. Separate them
into logarithmically many categories: their work-window choice and the
initial block of machines subject to a count bound, value-tree depth,
and dyadic scales of the remaining coordinates. Process groups in a
fixed order and record cumulative support sizes in each category.
Complete a whole group before stopping. The single-group bound in
Lemma~\ref{lem:7.1} limits the overshoot to $\widetilde O_d(u^d)$.

Outputs whose exact count coordinates are all zero cost at most
$\widetilde O_d(u^r)$ per value node and are charged to
$\widetilde O_d(Nu^r)$. For every other output, fix its exact count
vector. At a fixed value depth, the ranges of its exact work in any
coordinate with positive count are disjoint across different value
intervals. Thus taking the union of work proxies over value nodes in a
group, and forgetting counts, loses only a polynomial-in-$b$ factor.
Recording all intermediate supports introduces only another such factor.
These factors are all powers of $L$.

For a fixed category, put zero and axis projections into each group set
$S_j$. In a coordinate stored exactly, the grid unit is $\gamma_i=1$.
One can use the integer bound $M_i=\lceil4b^2u\rceil$, since the table
selects at most $b^2$ jobs for the count-bounded machines and every job
has work below $2u$. In a positive approximate coordinate the unit is
$\gamma_i=K_i/U$, with common dyadic scale $K_i$, and take $M_i=16U$
with suitable constant enlargement. Normalization loses only
logarithmic factors as described in Lemma~\ref{lem:6.1}. All positive
input work is at least $u$; sufficiently accurate proxies therefore
have $K_i\ge u/4$. Consequently
\begin{equation}\label{eq:10}
 M_i\ge u,\qquad M_i\gamma_i>2u.
\end{equation}
For an approximate coordinate that is zero throughout a category, set
$M_i=16U$ and $\gamma_i=1$. Its index is zero in every set. Whenever
a coordinate is identically zero, all sets lie in the corresponding face,
and the threshold below includes the face term and cannot trigger in
that category.

Write $V=\prod_i(M_i+1)$. By \eqref{eq:3}, choose common bounds
$S_j\subseteq\prod_i[0,D_i u]$ and set
\[
 R=64(d+1)\max\left\{1,\max_i\frac{\ell D_i}{\kappa_i}\right\},
 \qquad H=1+\lceil\log_2(\ell+2)\rceil.
\]
The assumptions give $R=L^{O_d(1)}$ and $V=\widetilde O_d(u^d)$.
Stop when
\begin{equation}\label{eq:11}
 \sum_j|S_j|\ge
 C_dRH^2\max\left\{V,\ell\max_i\frac{V}{M_i+1}+1\right\}.
\end{equation}
Choose $C_d\ge4C_*$, where $C_*=1+64d$ is the constant of
Lemma~\ref{lem:9.1}. This threshold is $\widetilde O_d(u^d)$. If no
category reaches it, all recorded supports, and hence all canonical
families, fit the claimed budget.

If a category reaches the threshold, apply Lemma~\ref{lem:9.1} to its
projection-closed sets on the indicated grids. Its hypotheses are
precisely the bounds on $R$ and $M_i$ and inequality \eqref{eq:11}.
The lemma selects whole input groups of total work at most $P/(2d+2)$
whose sum contains the required grid.

Every selected proxy has a physical partial-assignment preimage on its
own group. Its relative errors sum to $O(\kappa_i)$, since the total
selected proxy range is bounded by $\kappa_i u$ and the internal relative
error is $1/(uL^{O(1)})$. The constructed sets with their provenance
represent the grid; no explicit computation of the grid coordinates is
required.

Return the selected sets to the merge procedure in Section~\ref{sec:11}.
The enlarged range $D_i u$ is used only on this terminating branch. On
every continuing branch the balanced partition supplies the smaller
budget for the next round.
\end{proof}

\subsection{The aggregate support charge}\label{sec:10.1}

Here is the precise reason that the number of physical groups does not
multiply $u^d$. Fix a category consisting of a window specifying which
machines receive positive work, its initial block of count-bounded
machines, a value-tree depth, and dyadic scales of the approximate
coordinates. Let $a$ be the number of count-bounded machines and
$r=d-a$. Let $S_{j,\xi}$ be the union of its normalized work proxies in
group $j$, augmented by zero and axis projections. Counts are omitted
only when forming this union; they remain part of each mixed-table
computation.

First fix an exact count vector $q\ne0$. If $q_i>0$, all its exact work
in coordinate $i$ from a value interval $[v,v+\lambda)$ lies in
\[
 [q_i v,q_i(v+\lambda)).
\]
At one depth these intervals are disjoint for distinct value nodes.
A fixed count vector and fixed work vector can therefore come from at
most one value node. There are at most $(b^2+1)^a$ count vectors.
The number of hash maps, bucket-tree nodes and scale pairs is polynomial
in $b$ and $\log u$. The constant normalization multiplicity proved
above then bounds all archived entries with $q\ne0$, including
intermediate products, by a logarithmic factor times
$\sum_j|S_{j,\xi}|$.

Entries with $q=0$ have only $r<d$ work coordinates and cost
$\widetilde O_d(u^r)$ per nonempty value node. There are
$\widetilde O_d(N)$ such nodes over the entire forest. Likewise, at each
depth the total number of zero-or-one bucket calls is
$\widetilde O_d(N)$: each occurrence belongs to exactly one physical
group and one value interval, and the additional map and bucket factors
are logarithmic. All lower relative lists and all lower canonical
families, including their explicitly listed incidences, consequently
cost $\widetilde O_d(Nu^{d-1})$. The same bound covers subproblems with
fewer than $d$ active machines, since there are at most $O_d(u)$ physical
groups.

Thus for one batched call the actual construction work and family
incidences are bounded by
\begin{equation}\label{eq:12}
 L^{C'_d}\left(N+Nu^{d-1}+
 \sum_\xi\sum_{j\ \mathrm{processed}}|S_{j,\xi}|\right),
\end{equation}
with a fixed exponent also depending on the requested canonical and
precision parameters. There are only logarithmically many categories.
Check every category after finishing each physical group. Before a
threshold is reached its accumulated sum is $\widetilde O_d(u^d)$.
Completing the last group costs another $\widetilde O_d(u^d)$ by the
single-input estimate in Lemma~\ref{lem:7.1}. Therefore
\eqref{eq:12} is $\widetilde O_d(N+u^d)$ both when all families are
completed and when the first dense certificate is returned. This is an
output-accounting argument for the implemented sequence of full
convolutions, not just a bound on the desired final tables.

\section{Merging, extension, and correctness}\label{sec:11}\label{sec:completion}

We implement the final merge and grid-extension subroutines of
Section~\ref{sec:11.1}, then prove the normalized algorithm's invariant,
termination, error bound, and recovery guarantee.

\begin{lemma}[Anisotropic merge and extension]\label{lem:11.1}
Suppose stored sets on $\ell=O_d(u)$ disjoint groups have coordinate
ranges $[0,D_i u]$, with $D_i\ge1$, have zero and axis projections,
satisfy $\ell D_i\le L^{O_d(1)}\kappa_i$, and have total stored size
$\widetilde O_d(u^d)$. Assume that each stored point has a physical
partial-assignment witness with relative coordinate error at most $1/u$,
and that the required input profiles are covered with the same relative
error bound. They can be merged in
$\widetilde O_d(N+u^d)$ time, either preserving their target sum with
error $\widetilde O_d(\kappa_i)$ or producing a fixed-reserve approximate
grid. If an initial fixed-reserve grid was represented, a final such
grid is represented as well. Under \eqref{eq:1}, the grid can be
extended to cover the entire required partial window in the same bound.
\end{lemma}

\begin{proof}
The construction follows the sumset merge framework of Chen
et al.~\cite[Lemmas~5.7--5.8]{chen2027}. We give its coordinate-dependent
accounting explicitly. At level $h$ use units $\gamma_{h,i}=2^hD_i$;
normalized supports lie in a box of side $O_d(u)$ and their full sumsets
are computed sparsely. Stop a level at a threshold
\[
 C_d\Lambda\log^2(u+2)
 \max\{(C_d u+1)^d,k(C_d u+1)^{d-1}+1\},
 \qquad
 \Lambda=\max\left\{1,\max_i\frac{\ell D_i}{\kappa_i}\right\},
\]
where $k\le\lceil\ell/2^h\rceil$. This costs
$\widetilde O_d(u^d)$. If triggered, take the lightest fixed fraction
$\Theta_d(1/\Lambda)$ of a large-support prefix. Its physical work is
small and its summed upper endpoints are at most $\kappa u$.
Lemma~\ref{lem:9.1}, with Lemma~\ref{lem:4.8}, gives the required grid.
Continue only with selected sets.

If no trigger occurs, finish the level. Summed rounding loss over
logarithmically many levels is
$\widetilde O_d(\ell D_i)=\widetilde O_d(\kappa_i)$, also for any grid
retained by a selection. Since $u\ge2$, a proxy coordinate bounded by
$D_i u$ has physical error at most $2D_i$. The initial coverage and
soundness errors therefore sum to at most
$2\ell D_i=\widetilde O_d(\kappa_i)$ in coordinate $i$. Use the last
dense selection if several occur.

The extension follows from Lemma~\ref{lem:11.2} below, with
$E_i=\widetilde O_d(\kappa_i)$. It uses only the stored approximation
to the grid and its physical reserve, so the algorithm need not compute
the grid's base or spacings. That lemma also specifies the two error
contributions when a final proxy chooses a different physical preimage.
\end{proof}

\begin{lemma}[Extension of a represented grid]\label{lem:11.2}
Assume \eqref{eq:1}. Let $J'$ be a fixed reserve of work at most
$P/(2d+2)$. Suppose a stored list $A\subseteq\mathbb R_{\ge0}^d$
represents an axis grid
\[
 G=\prod_{i=1}^d\{a_i+kh_i:0\le k\le M_i\},
 \qquad b_i=a_i+M_i h_i,
\]
where $0\le a_i\le b_i\le\kappa_i u$, $b_i-a_i>2u$, and
$0<h_i\le\kappa_i$. More precisely, every $g\in G$ has $x\in A$
with $|x_i-g_i|\le E_i$, and every $x\in A$ has a stored physical
partial assignment on $J'$ with the same coordinate error bound.
Suppose $E_i/\kappa_i=L^{O_d(1)}$ or smaller and
$|A|=\widetilde O_d(u^d)$.

Without knowing $G$ explicitly, one can construct an approximate
profile list for the entire admissible window in
$\widetilde O_d(N+u^d)$ time. Its coverage and soundness errors are at
most $E_i+3\kappa_i$ and $E_i+2\kappa_i$, respectively. A physical assignment recovered for a target
therefore differs from that target by at most $2E_i+5\kappa_i$ in
coordinate $i$.
\end{lemma}

\begin{proof}
The outside work is at least
\[
 \left(1-\frac{1}{2d+2}\right)P
 \ge\left(1+\frac{1}{2d}\right)\sum_i\kappa_i u
 =c_d\sum_i\kappa_i u.
\]
Choose disjoint outside lists $Y_i$ of total work
$s_i^{\mathrm{out}}\le c_d\kappa_i u$ with
$s_i^{\mathrm{out}}>c_d\kappa_i u-2u$. To do this, process the
coordinates in order and take successive remaining jobs until the next
job would exceed the current bound; leave that job for the next
coordinate. Every job is smaller than $2u$, which proves the deficit
bound. The remaining total work always suffices for the remaining
bounds, because the work already removed is at most the sum of the
earlier bounds. The superscript distinguishes these list totals from
the machine speeds $s_i$.

Write $0=t_{i,0}<t_{i,1}<\cdots<t_{i,q_i}=s_i^{\mathrm{out}}$ for the
prefix works of $Y_i$. Consecutive differences are smaller than $2u$.
The intervals $[a_i+t_{i,j},b_i+t_{i,j}]$ therefore overlap and cover
$[a_i,b_i+s_i^{\mathrm{out}}]$. Its lower endpoint is at most
$\kappa_i u$, and its upper endpoint exceeds $c_d\kappa_i u$, since
$b_i>2u$. Given any target $v$ in the admissible window, choose
independently in each coordinate a prefix and a grid coordinate with
\[
 |v_i-(g_i+t_{i,j_i})|\le h_i\le\kappa_i.
\]
The selected grid coordinates form a point of the Cartesian grid $G$.
Its represented reserve assignment and the selected prefixes use
disjoint physical jobs.

The algorithm retains from $A$ the points in the known box
$\prod_i[0,\kappa_i u+E_i]$, using the nonnegative proxies of the
construction. All representatives just used survive. Round retained
coordinates and all prefix works down in units $\kappa_i$. Compute
the sum of the rounded reserve list and the $d$ one-dimensional prefix
lists by exact convolution on this grid. For the target above,
replacing $g$ by its proxy loses at most $E_i$, and the two roundings
lose less than $2\kappa_i$. Coverage error is at most
$E_i+3\kappa_i$. Every stored sum has a physical preimage at distance
at most $E_i+2\kappa_i$, proving soundness. Adding these two estimates
gives the stated physical recovery error. Deduplication preserves
these bounds because each retained preimage is certified against the
same stored point.

The reserve box and each full intermediate convolution have
$\widetilde O_d(u)$ indices per coordinate: the side lengths in grid
units are $O_d(u+E_i/\kappa_i+1)$. There are only $d$ convolutions.
Forming the prefixes costs $O(N)$, and all stored sets and witnesses
cost $\widetilde O_d(u^d)$. Finally retain the desired window expanded
by $E_i+3\kappa_i$; no needed representative is lost. Neither
constructing the prefixes nor computing the convolutions uses the
unknown grid itself.
\end{proof}

\subsection{Correctness of the normalized algorithm}
\label{sec:normalized-correctness}

\begin{proposition}[Normalized partial-profile algorithm]\label{prop:11.3}
For every fixed dimension $d$, every normalized admissible partial
window has a deterministic $\widetilde O_d(N+u^d)$ approximation with
coordinate error $\widetilde O_d(\kappa_i)$ and physical recovery.
\end{proposition}

\begin{proof}
We verify the procedure in Section~\ref{sec:11.1}, with its fixed allowance $D$.
Start with one physical group and common budgets
$c_i^{(0)}=c_d\kappa_i$. At each stage apply the batched construction.
A dense outcome terminates halving; invoke Lemma~\ref{lem:11.1} on
its stored certificate and extend it. Otherwise apply the work halver
to the collected families and replace every current physical group
by its two parts. Use the common recurrence
\[
 c_i^{(h+1)}=(1/2+L^{-2})c_i^{(h)}+D.
\]
Stop when $\min_i c_i^{(h)}\le4D$, enlarging this constant slightly
if needed. There are $O_d(\log u)$ stages. If
$\min_i c_i^{(0)}\le4D$, skip halving.

Write $a=1/2+L^{-2}$. At depth $h$,
\[
 c_i^{(h)}=a^h c_i^{(0)}+D\frac{1-a^h}{1-a}.
\]
For $L\ge4$ the second term is less than $3D$. While the minimum
exceeds $4D$, the first term in its coordinate therefore exceeds $D$.
Contraction gives $h=O_d(\log(u+2))$, so
$(2a)^h=(1+2/L^2)^h=O_d(1)$. Including the first stopping level changes
$2^h$ by at most a factor two. Consequently
\[
 2^h c_i^{(h)}=O_d(\kappa_i+2^hD),\qquad
 2^h=O_d(1+\kappa_{\min}/D).
\]
Thus the nonempty-group count $\ell_h\le2^h$ and the budgets satisfy
\eqref{eq:9}; in fact
$\ell_h c_i^{(h)}=O_d(\kappa_i+D)$, and $D$ is only logarithmic.
The batched cost applies at every stage. For the finitely many smaller
$u$ where a chosen fixed power of $L$ exceeds $u$, exhaustive
enumeration of the $O_m(u)$ jobs is absorbed by a constant depending
only on $m$.

Completeness follows by replacing the restriction of a target profile
independently within each physical group and then restricting it to the
two parts. The halver provides exactly the next work budget. The
accumulated relative replacement error is logarithmically many times
$1/(uL^t)$ and is absorbed into $\widetilde O_d(\kappa_i)$ by choosing
$t$ large enough.

At the last stage, one machine has a logarithmic work-count budget.
Build the mixed table on each entire remaining group, taking that
machine as the sole member of the count-bounded block and $b$ larger
than its count bound. All lower-dimensional calls over the groups
cost $\widetilde O_d(Nu^{d-1})\subseteq\widetilde O_d(u^d)$.
Use the final-table alternative in Lemma~\ref{lem:10.1}. If dense,
finish its certificate. Otherwise all leaf tables have total size
$\widetilde O_d(u^d)$ and ranges \eqref{eq:3}; their budgets satisfy
the hypotheses of Lemma~\ref{lem:11.1}. Complete their merge and
retain the desired window expanded by the certified coordinate
errors, with the filtering rule in Section~\ref{sec:5.1}.

Every reported point has stored physical provenance. Backtracking
chooses at most one point per disjoint physical leaf group, then one
zero-or-one count-bounded choice in each bucket and one
lower-dimensional profile witness in its remaining jobs. No large
witness needed to be expanded during canonical-family generation.
The total recovery scans are charged to stored constructions, and
each physical occurrence is assigned at most once; unused occurrences
are assigned to the implicit machine.
\end{proof}

\subsection{Details of the merging cost and recovery}\label{sec:11.2}

At the first merging level round a point in coordinate $i$ down in
units $D_i$; at level $h$ use units $2^hD_i$. A group containing at
most $2^h$ original groups has coordinate range at most $2^hD_i u$.
Thus a full pair product, before any clipping, has at most
$(2u+1)^d$ positions on its level grid. Finish the current pair before
testing a stopping threshold. The cost of this overshoot is
$\widetilde O_d(u^d)$, and the cumulative cost below the threshold
has the same bound. Add zero and all axis projections to the initial
sets and retain them throughout. This increases their size by at most
a factor of $d+1$, plus one entry per set; projected witnesses unassign
the jobs on the other explicit machines. Projection and rounding commute,
so these closure properties persist.

The density lemma is applied to completed pairs, which are disjoint
physical groups. At level $h$ there are at most
$\lceil\ell/2^h\rceil$ such groups and the product of this count with
the range parameter is $O(\ell D_i)$. Choose $R$ as the dimensional
constant in Lemma~\ref{lem:9.1} times
$\max\{1,\max_i\ell D_i/\kappa_i\}$. The universe has
$M_i=O_d(u)$ with $M_i\ge u$ and $M_i2^hD_i>2u$ after constant
enlargement. Its volume and face term are
$\widetilde O_d(u^d)$. If density occurs, selected pairs alone replace
the current list; previously processed but unselected groups are
discarded from that branch. Every selected group is an actual union
of disjoint input groups. This is why its physical work, rather than
the work of a particular witness, can be bounded. Starting with the
level bound and pairing again gives at most $O(\log(\ell+2))$ further
levels.

For any represented sum, at one level rounding loses at most
$O(\ell D_i)$ in coordinate $i$, because there are at most
$O(\ell/2^h)$ contributing groups. The total loss is
$O(\ell D_i\log(\ell+2))$. When no new dense selection occurs, every
old grid point retains a nearby represented sum. If a new selection
occurs, use its grid and its whole physical reserve in place of the
old certificate. Hence the last such selection has the asserted error
and reserve guarantee. The same argument bounds soundness errors,
since every stored sum has a disjoint witness.

Backtracking one final output selects only one alternative at each
choice record and both children only at a sum record on disjoint job
sets. In a bucket, a selected occurrence assigned to a count-bounded
machine is removed before invoking the lower-dimensional witness.
An archived intermediate record chooses its own map and bucket
subtree; all unused buckets are empty. Axis projection retains the
jobs assigned to one machine and unassigns the others. Outside
translation jobs are disjoint from the entire reserve. These rules
prove physical soundness inductively. Only the selected final
assignment is expanded, so no factor equal to the number of original
jobs is paid for every stored point.

\paragraph{Closing the dimension induction.}
The zero-dimensional statements are immediate. At dimension $d$, the
already established partial-profile solvers in smaller dimensions yield
the relative lists used by Lemma~\ref{lem:7.1}, through
Lemmas~\ref{lem:12.1} and~\ref{lem:5.1}. That construction proves $C_d$,
and the results of this section prove $R_d$. The conditional reduction in
Lemma~\ref{lem:12.1} then supplies complete profiles on $d+1$ machines;
Lemma~\ref{lem:5.1} supplies the dimension-$d$ relative lists for the next
inductive steps. This establishes every profile solver used by the
threshold-test procedure without a same-dimension recursive call.

\section{Correctness of the threshold test and makespan search}
\label{sec:12}\label{sec:reduction}

The profile subroutines are now established. We return to the procedure
of Section~\ref{sec:threshold-procedure}, using its notation and fixed
precision parameters. The grouping and normalization reductions have
already been proved; it remains to verify the class merge, restore the
original works, and justify the makespan search.

\begin{proof}[Proof of Lemma~\ref{lem:12.3}]
The test uses the dual-approximation interface of Hochbaum and
Shmoys~\cite{hochbaum1988} and the normalization framework in
\cite[Appendix~C, proof of Lemma~3.2]{chen2027}.
If $T\ge\OPT$, both preliminary inequalities hold.
Lemma~\ref{lem:12.2} preserves feasibility at the enlarged capacities
$\bar t$, and Lemma~\ref{lem:integer-normalization} preserves that
assignment in every class. If no grouped or retained job remains, the
residual work is less than $b<t_1$, so immediate acceptance is valid.

\paragraph{Class profiles and the common grid.}
Apply Lemma~\ref{lem:12.1} to each class, using the now-established
partial-profile solvers, and restore its scale $\alpha$. Its error in
coordinate $i$ is
\[
 \alpha\,\widetilde O_m(t_i^{(\alpha)}/u)
 \le\widetilde O_m(\theta t'_i).
\]
Absent coordinates remain exactly zero. There are only
$O_m(\log(u+2))$ classes. Rounding each explicit coordinate down in
units $\theta t'_i$ adds at most one such unit per class. Consequently
the constants $C_{\mathrm{err}},a_m$ in the definition of $e$ can be
chosen to bound the total coordinate error by $e t'_i$ in every
complete sum, for both coverage and physical soundness. Class witnesses
concern disjoint jobs, so their sum remains a physical assignment.

\paragraph{The two scales in the last merge.}
Explicit coordinates in a feasible partial sum stay below
$(1+e)t'_i$. Reconstructing the omitted coordinate increases its
absolute error by at most
$e\sum_{i=2}^k t'_i\le\eta t'_1$, because $t'_1$ is the largest
capacity and $\eta=me$. Clipping that coordinate at zero cannot increase
its error. Thus the same acceptance level $(1+\eta)t'_i$ works for all
machines. Every partial sum of a feasible assignment is bounded by its
full nonnegative sum, so these margins preserve every required input
and intermediate representative. The root therefore retains a point
whenever $T\ge\OPT$.

Conversely, any retained final proxy has a physical preimage whose work
in the common rounded units is at most $(1+2\eta)t'_i$ on every
machine, including the omitted one. This follows by adding the
soundness error to the acceptance level; it does not require the
accepted proxy to be an exact feasible profile.

\paragraph{Restoring the original jobs and choosing the precision.}
The two rounding inequalities in Lemma~\ref{lem:integer-normalization}
show that restoring works multiplies the common rounded work by at most
$\Delta(1-\theta)^{-2}$. Since $\Delta t'_i\le\bar t_i$,
unpacking the groups and adding the residual set to machine one gives
work at most
\[
 \left((1+4\theta)(1+2\eta)(1-\theta)^{-2}
       +\frac{2\theta}{m}\right)t_i
 =\bigl(1+\widetilde O_m(\theta)\bigr)t_i
\]
on every retained machine, with zero work on the others. The residual
term is needed only for machine one; the display is a common bound for
all retained machines. With $u$ chosen as in
Section~\ref{sec:threshold-procedure}, sufficiently large fixed $a,C$
make this factor at most $1+\eps/4$. Enlarging $C$ handles the bounded
range of larger $\eps$ and ensures $u\ge8m$ and $\eta\le1$.
Dividing by $s_i$ proves the claimed makespan bound for every acceptance.

\paragraph{Running time and recovery.}
Every class has at most $k\le m$ retained machines. Its complete-profile
call costs $\widetilde O_m(N+u^{k-1})$, and the logarithmic number of
classes changes only the suppressed factors. On the common grid, a full
pair product before filtering has at most $O_m(u^{k-1})$ cells when
$\eta\le1$. Sparse convolution with witnesses therefore performs each
class merge within that bound up to logarithmic factors. The job scans,
all profile calls and merges, and recovery of one schedule have total
cost $\widetilde O_m(n+u^{m-1})=
\widetilde O_m(n+\eps^{-(m-1)})$.
No step uses a bound on $t_1/t_m$.
\end{proof}

\subsection{Makespan search}
\begin{proof}[Proof of Theorem~\ref{thm:1.1}]
The dimension induction is closed in Section~\ref{sec:completion}, and
Lemma~\ref{lem:12.3} now provides the two guarantees required by the
search in Section~\ref{sec:algorithm}.

We use a dual-approximation search~\cite{hochbaum1988}. An empty job
list is returned immediately. For positive total work, set
$L_{\mathrm{search}}=P/\sum_i s_i$ and
$U_{\mathrm{search}}=P/s_{\max}$. Then
$L_{\mathrm{search}}\le\OPT\le U_{\mathrm{search}}$ and
$U_{\mathrm{search}}/L_{\mathrm{search}}\le m$. Keep the feasible
schedule assigning all jobs to a fastest machine as the initial
upper-endpoint schedule. Bisect the numeric interval. A rejection
implies $T<\OPT$, so replace the lower endpoint by $T$; an
acceptance gives an actual schedule and permits replacing the
upper endpoint by $T$. An accepted $T$ may be below $\OPT$, which
is harmless. After $O_m(\log(1/\varepsilon+2))$ tests the interval
has width at most $(\varepsilon/4)L_{\mathrm{initial}}$. The final
accepted endpoint is at most $(1+\varepsilon/4)\OPT$, or remains
the initial genuinely feasible endpoint with the same conclusion.
Its schedule has makespan at most
$(1+\varepsilon/4)^2\OPT\le(1+\varepsilon)\OPT$. This reasoning
uses the test's two guarantees and does not assume monotonicity
inside its approximation uncertainty interval. The search contributes
only logarithmic overhead.
\end{proof}

\section{Conclusion}
\label{sec:conclusion}
For fixed $m$, the deterministic algorithm uses
$\softO{m}{n+\eps^{-(m-1)}}$ word operations. It returns a
$(1+\eps)$-approximate schedule for every choice of positive speeds. Balancing a jointly realizable representative gives each machine
its own error budget. Counting the intermediate tables across job groups keeps the
cost of finding those representatives within the accuracy exponent of the
randomized algorithm of Chen et al.\ \cite[Theorem~1.1]{chen2027}.

Two questions remain. Can one obtain small explicit logarithmic powers in the
deterministic running time? Can one improve the accuracy exponent for computing a
single makespan-minimizing schedule by avoiding the construction of lists
representing all relevant workloads?

\section*{AI disclosure}
The results of this paper were obtained with the help of ChatGPT Pro 6.



\begin{thebibliography}{22}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Alon et~al.(1995)Alon, Yuster, and Zwick]{ayz1995}
Noga Alon, Raphael Yuster, and Uri Zwick.
\newblock Color-coding.
\newblock \emph{Journal of the ACM}, 42\penalty0 (4):\penalty0 844--856, 1995.
\newblock \doi{10.1145/210332.210337}.
\newblock URL \url{https://www.tau.ac.il/~nogaa/PDFS/col5.pdf}.

\bibitem[Aumann et~al.(2011)Aumann, Lewenstein, Lewenstein, and
  Tsur]{aumann2011}
Yonatan Aumann, Moshe Lewenstein, Noa Lewenstein, and Dekel Tsur.
\newblock Finding witnesses by peeling.
\newblock \emph{ACM Transactions on Algorithms}, 7\penalty0 (2), 2011.
\newblock \doi{10.1145/1921659.1921670}.
\newblock URL \url{https://www.cs.bgu.ac.il/~dekelts/publications/peeling.pdf}.
\newblock Article 24; Theorem 12.

\bibitem[Bringmann(2017)]{bringmann2017}
Karl Bringmann.
\newblock A near-linear pseudopolynomial time algorithm for subset sum.
\newblock In \emph{Proceedings of the Twenty-Eighth Annual ACM-SIAM Symposium
  on Discrete Algorithms (SODA)}, pages 1073--1084. SIAM, 2017.
\newblock \doi{10.1137/1.9781611974782.69}.

\bibitem[Bringmann et~al.(2022)Bringmann, Fischer, and Nakos]{bringmann2022}
Karl Bringmann, Nick Fischer, and Vasileios Nakos.
\newblock Deterministic and {Las Vegas} algorithms for sparse nonnegative
  convolution.
\newblock In \emph{Proceedings of the 2022 Annual ACM-SIAM Symposium on
  Discrete Algorithms (SODA)}, pages 3069--3090. SIAM, 2022.
\newblock \doi{10.1137/1.9781611977073.119}.
\newblock URL \url{https://arxiv.org/abs/2107.07625}.
\newblock Full version: arXiv:2107.07625, Theorem 1.1.

\bibitem[Chan(2026)]{chan2026}
Timothy~M. Chan.
\newblock Derandomizing pseudopolynomial algorithms for subset sum.
\newblock In \emph{Proceedings of the 2026 Annual ACM-SIAM Symposium on
  Discrete Algorithms (SODA)}, pages 3600--3610. SIAM, 2026.
\newblock \doi{10.1137/1.9781611978971.131}.
\newblock URL \url{https://arxiv.org/abs/2601.01390}.
\newblock Full version: arXiv:2601.01390v1.

\bibitem[Chazelle(2000)]{chazelle2000}
Bernard Chazelle.
\newblock \emph{The Discrepancy Method: Randomness and Complexity}.
\newblock Cambridge University Press, 2000.
\newblock \doi{10.1017/CBO9780511626371}.
\newblock URL \url{https://www.cs.princeton.edu/~chazelle/pubs/book.pdf}.

\bibitem[Chen et~al.(2026)Chen, Hu, Lian, Mao, and Zhang]{chen2027}
Lin Chen, Tingwei Hu, Jiayi Lian, Yuchen Mao, and Guochuan Zhang.
\newblock Faster approximation schemes for scheduling on related machines.
\newblock Public manuscript, STOC 2027 submission 796, 2026.
\newblock URL
  \url{https://github.com/sigact-stoc/stoc2027/releases/download/papers-1/796.pdf}.
\newblock Public submission posted November 2026; accessed November 20, 2026.

\bibitem[Fishkin et~al.(2008)Fishkin, Jansen, and Mastrolilli]{fishkin2008}
Aleksei~V. Fishkin, Klaus Jansen, and Monaldo Mastrolilli.
\newblock Grouping techniques for scheduling problems: Simpler and faster.
\newblock \emph{Algorithmica}, 51:\penalty0 183--199, 2008.
\newblock \doi{10.1007/s00453-007-9086-6}.

\bibitem[Fredman et~al.(1984)Fredman, Koml{\'o}s, and Szemer{\'e}di]{fks1984}
Michael~L. Fredman, J{\'a}nos Koml{\'o}s, and Endre Szemer{\'e}di.
\newblock Storing a sparse table with {O}(1) worst case access time.
\newblock \emph{Journal of the ACM}, 31\penalty0 (3):\penalty0 538--544, 1984.
\newblock \doi{10.1145/828.1884}.

\bibitem[Graham et~al.(1979)Graham, Lawler, Lenstra, and {Rinnooy
  Kan}]{graham1979}
Ronald~L. Graham, Eugene~L. Lawler, Jan~Karel Lenstra, and Alexander H.~G.
  {Rinnooy Kan}.
\newblock Optimization and approximation in deterministic sequencing and
  scheduling: A survey.
\newblock \emph{Annals of Discrete Mathematics}, 5:\penalty0 287--326, 1979.
\newblock \doi{10.1016/S0167-5060(08)70356-X}.

\bibitem[Hamidoune(2008)]{hamidoune2008}
Yahya~O. Hamidoune.
\newblock Some additive applications of the isoperimetric approach.
\newblock \emph{Annales de l'Institut Fourier}, 58\penalty0 (6):\penalty0
  2007--2036, 2008.
\newblock \doi{10.5802/aif.2404}.
\newblock URL \url{https://www.numdam.org/article/AIF_2008__58_6_2007_0.pdf}.

\bibitem[Hochbaum and Shmoys(1988)]{hochbaum1988}
Dorit~S. Hochbaum and David~B. Shmoys.
\newblock A polynomial approximation scheme for scheduling on uniform
  processors: Using the dual approximation approach.
\newblock \emph{SIAM Journal on Computing}, 17\penalty0 (3):\penalty0 539--551,
  1988.
\newblock \doi{10.1137/0217033}.

\bibitem[Horowitz and Sahni(1976)]{horowitz1976}
Ellis Horowitz and Sartaj Sahni.
\newblock Exact and approximate algorithms for scheduling nonidentical
  processors.
\newblock \emph{Journal of the ACM}, 23\penalty0 (2):\penalty0 317--327, 1976.
\newblock \doi{10.1145/321941.321951}.

\bibitem[Jansen(2010)]{jansen2010}
Klaus Jansen.
\newblock An {EPTAS} for scheduling jobs on uniform processors: Using an {MILP}
  relaxation with a constant number of integral variables.
\newblock \emph{SIAM Journal on Discrete Mathematics}, 24\penalty0
  (2):\penalty0 457--485, 2010.
\newblock \doi{10.1137/090749451}.

\bibitem[Jansen and Mastrolilli(2010)]{jansenmastrolilli2010}
Klaus Jansen and Monaldo Mastrolilli.
\newblock Scheduling unrelated parallel machines: linear programming strikes
  back.
\newblock Technical Report 1004, Christian-Albrechts-Universit{\"a}t zu Kiel,
  March 2010.
\newblock URL \url{https://d-nb.info/1020285699/34}.

\bibitem[Jansen and Porkolab(2001)]{jansen2001}
Klaus Jansen and Lorant Porkolab.
\newblock Improved approximation schemes for scheduling unrelated parallel
  machines.
\newblock \emph{Mathematics of Operations Research}, 26\penalty0 (2):\penalty0
  324--338, 2001.
\newblock \doi{10.1287/moor.26.2.324.10559}.

\bibitem[Jansen et~al.(2016)Jansen, Klein, and Verschae]{jansen2016}
Klaus Jansen, Kim-Manuel Klein, and Jos{\'e} Verschae.
\newblock Closing the gap for makespan scheduling via sparsification
  techniques.
\newblock In \emph{43rd International Colloquium on Automata, Languages, and
  Programming (ICALP 2016)}, volume~55 of \emph{Leibniz International
  Proceedings in Informatics (LIPIcs)}, pages 72:1--72:13. Schloss Dagstuhl --
  Leibniz-Zentrum f{\"u}r Informatik, 2016.
\newblock \doi{10.4230/LIPIcs.ICALP.2016.72}.

\bibitem[Jansen et~al.(2026)Jansen, Schumacher, and Solis-Oba]{jansen2026}
Klaus Jansen, Bj{\"o}rn Schumacher, and Roberto Solis-Oba.
\newblock Faster {EPTAS} for scheduling on uniform machines.
\newblock In \emph{Proceedings of the 38th ACM Symposium on Parallelism in
  Algorithms and Architectures (SPAA)}, pages 1--12. ACM, 2026.
\newblock \doi{10.1145/3816782.3819183}.
\newblock URL \url{https://d-nb.info/1378898001/34}.
\newblock Preliminary technical report: Kiel University, Bericht Nr. 2501,
  September 2025.

\bibitem[Koiliaris and Xu(2019)]{koiliaris2019}
Konstantinos Koiliaris and Chao Xu.
\newblock Faster pseudopolynomial time algorithms for subset sum.
\newblock \emph{ACM Transactions on Algorithms}, 15\penalty0 (3):\penalty0
  40:1--40:20, 2019.
\newblock \doi{10.1145/3329863}.
\newblock Preliminary version in SODA 2017.

\bibitem[Lev(1997)]{lev1997}
Vsevolod~F. Lev.
\newblock Optimal representations by sumsets and subset sums.
\newblock \emph{Journal of Number Theory}, 62\penalty0 (1):\penalty0 127--143,
  1997.
\newblock \doi{10.1006/jnth.1997.2012}.

\bibitem[Sahni(1976)]{sahni1976}
Sartaj~K. Sahni.
\newblock Algorithms for scheduling independent tasks.
\newblock \emph{Journal of the ACM}, 23\penalty0 (1):\penalty0 116--127, 1976.
\newblock \doi{10.1145/321921.321934}.

\bibitem[S{\'a}rk{\"o}zy(1989)]{sarkozy1989}
Andr{\'a}s S{\'a}rk{\"o}zy.
\newblock Finite addition theorems, {I}.
\newblock \emph{Journal of Number Theory}, 32\penalty0 (1):\penalty0 114--130,
  1989.
\newblock \doi{10.1016/0022-314X(89)90102-9}.

\end{thebibliography}
\end{document}